\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1.05in,includefoot]{geometry}
\usepackage{array,booktabs,longtable}
\usepackage{listings}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=red,urlcolor=blue,pdftitle={Disproof of Thirteen Proposed Statements in Ring Theory and Nonassociative Algebra},pdfauthor={}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\title[Disproof of Thirteen Statements]{Disproof of Thirteen Proposed Statements in Ring Theory and Nonassociative Algebra}
\author{}
\address{Zhili College, Tsinghua University, Beijing 100084, China}
\email{tangqy24@mails.tsinghua.edu.cn}
\date{January 4, 2027}
\begin{document}
\begin{abstract}
No nonidentity polynomial without constant term on right alternative rings takes its values universally in the right nucleus, the left nucleus, or the alternative nucleus (Zhevlakov, recorded by 1982). A two-generated strongly right alternative ring of nil index three need not have a finite normal series with associative factors, nor be solvable (Zhevlakov and Shirshov, recorded by 1982). In a free alternative ring, the ideal generated by commutators of the nucleus with the ring need not be contained in the nucleus (Slater, 1967). Left multiplication in a Cayley algebra need not define a right representation of the variety of alternative algebras (Slin'ko--Shestakov, 1974). Inertial subalgebras of a Jordan algebra over a Henselian local ring of characteristic three need not be conjugate (Zhelyabin, recorded by 1982). Over an infinite field of characteristic three, the variety generated by a three-dimensional bilinear-form Jordan algebra need not be special (Slin'ko, 1979). Over a field of characteristic zero, the ideal of identities of the split Cayley--Dickson algebra in a free alternative algebra need not be associative (Filippov, recorded by 1982). A nondiscrete Hausdorff field topology need not be an infimum of maximal nondiscrete compatible ring topologies (Arnautov, 1993). A Hausdorff ring topology need not extend to a Hausdorff ring topology on the monoid ring of a discrete monoid (Arnautov--Mikhalev, 1993). A Hausdorff ring topology on a division ring need not admit a coarser Hausdorff ring topology in which inversion is continuous (recorded by Arnautov, 1993). Over the rationals, a ring with zero upper nilradical can have a differential polynomial extension with nonzero Jacobson radical (Montgomery, 1993; Smoktunowicz, 2015 and 2017). This also disproves the characteristic-zero version of Amitsur's formula asked about by Smoktunowicz (2015) and gives a nonnil characteristic-zero algebra with Jacobson radical differential polynomial algebra, as requested in her 2017 existence question. An essential multilinear generalized polynomial identity involving a Hopf action need not imply an ordinary polynomial identity (Kharchenko, 1993).

\end{abstract}
\maketitle
\vspace{-2em}
\begingroup\small\setcounter{tocdepth}{1}
\let\originaltocsection\tocsection
\def\tocsection#1#2#3{\originaltocsection{#1}{#2}{#3%
  \ifcsname tocproblem#2\endcsname\space(\csname tocproblem#2\endcsname)\fi}}
\expandafter\def\csname tocproblem2\endcsname{D1.59}
\expandafter\def\csname tocproblem3\endcsname{D1.60, D1.162}
\expandafter\def\csname tocproblem4\endcsname{D1.125}
\expandafter\def\csname tocproblem5\endcsname{D1.132}
\expandafter\def\csname tocproblem6\endcsname{D2.41}
\expandafter\def\csname tocproblem7\endcsname{D2.95}
\expandafter\def\csname tocproblem8\endcsname{D2.111}
\expandafter\def\csname tocproblem9\endcsname{D3.2}
\expandafter\def\csname tocproblem10\endcsname{D3.6}
\expandafter\def\csname tocproblem11\endcsname{D3.8}
\expandafter\def\csname tocproblem12\endcsname{D3.58}
\expandafter\def\csname tocproblem13\endcsname{D3.97}
\tableofcontents\endgroup
\vspace{-1.7em}
\section{Introduction}
The \emph{Dniester Notebook} \cite{dn} originated at the First All-Union Symposium on Ring and Module Theory in Kishinev in 1968. Its first three editions appeared in 1969, 1976 and 1982. The fourth edition (1993) reprints the first two parts with updated annotations, and adds a third part of new questions. We use its numbering. The dates below distinguish problems recorded by 1982 from problems whose original publication is identifiable.

We give twelve counterexample constructions concerning thirteen numbered questions. For the monoid-ring question, the counterexample concerns Hausdorff extensions and extensions preserving discreteness of the monoid. The three nucleus conditions in Zhevlakov's polynomial question are addressed by one extension construction. One two-generated nil ring answers the questions of Zhevlakov and Shirshov simultaneously. Other examples concern a free alternative ring and the Cayley algebra, inertial and special Jordan algebras, identities of a Cayley--Dickson algebra, ring topologies on fields and rings, differential polynomial rings, and identities involving Hopf actions.

\medskip\noindent\textit{Right alternative rings.}
Zhevlakov's questions (Problems~1.59 and~1.60 of \cite{dn}) concern two distinct aspects of nonassociativity: polynomial values in the nuclei, and normal series with associative factors. The right, left and alternative nuclei need not coincide; see Kleinfeld and Smith \cite{KS92nuc}. The problem of polynomial values is related to the three-generator results of Murakami, Pchelintsev and Shashkov \cite{MPS22nuc}. Our extension transfers a nonzero value of a polynomial to a right alternative algebra where three particular associators are nonzero. For the normal-series question, we use an exterior coefficient algebra with a unilateral shift, and prove that its iterated associator ideals remain nonzero, starting from the cyclic multiplication table of Pchelintsev and Shashkov \cite{PS21series}. The same two-generated ring has nil index three, but is nonsolvable. This answers the question of Shirshov (Problem~1.162 of \cite{dn}).

\medskip\noindent\textit{Alternative rings and representations.}
Slater studied the nucleus and center of alternative rings in 1967 \cite{s2Slater}. His question on the ideal generated by commutators of the nucleus with the ring (Problem~1.125 of \cite{dn}) asks for a containment inside the nucleus in the free ring. A nuclear polynomial of Hentzel and Peresi \cite{s2HP} with a suitable superalgebra evaluation gives a counterexample; the verification includes the signed polynomial relations and an integral identity. In their 1974 work on representations in varieties of algebras \cite{s2SS}, Slin'ko and Shestakov asked whether left multiplication in a Cayley algebra is a right representation in the alternative variety. The ordinary, strict right-representation condition concerns identities linear in a module variable at the far left of an iterated product. We construct such an identity and evaluate the proposed action on a rational Cayley algebra.

\medskip\noindent\textit{Jordan and alternative algebras.}
Zhelyabin's inertial-subalgebra problem (Problem~2.41 of \cite{dn}) concerns conjugacy rather than existence of lifts of the radical quotient. Residue characteristic three, allowed by the question, plays a role in our example of two nonconjugate rank-nine subalgebras of a rank-54 algebra over a Henselian local ring. Slin'ko's 1979 problem on varieties of Jordan algebras of bilinear forms is answered by a finite-dimensional quotient of a three-generated subalgebra of a scalar extension of a product of two spin algebras. Its nonspeciality is proved by an identity forced by every associative realization. Filippov's question on the ideal of Cayley--Dickson identities in a free alternative algebra (Problem~2.111 of \cite{dn}) requires all three arguments of an associator to be identities of the Cayley algebra. Our example uses such arguments and an ordinary alternative algebra obtained from a four-dimensional superalgebra through a Grassmann extension.

\medskip\noindent\textit{Ring topologies.}
Three questions recorded in 1993 concern, respectively, infima of maximal ring topologies, Hausdorff extension of topologies to semigroup rings, and continuity of inversion after coarsening a ring topology on a division ring (Problems~3.2, 3.6 and~3.8 of \cite{dn}). On a perfect field of positive characteristic, Frobenius transports a ring topology into a finer ring topology and fixes every maximal nondiscrete ring topology. The first construction uses an explicit field topology not fixed by this transport. The distinction between lattice infima and compatible ring infima was studied by Shell \cite{ShellInf}; Arnautov and Ermakova \cite{AEFields} gave abundance results for maximal field topologies. The second uses a rational matrix direct limit with a rank--norm topology and a discrete monoid of partial bijections, so that continuity of the coefficient inclusion forces distinct monoid elements to be topologically indistinguishable. The third uses skew Laurent series with a nondiscrete Hausdorff topology in which suitable products of small elements exclude continuity of inversion in every coarser Hausdorff ring topology. Arnautov and Mikhalev established extension theorems for commutative unital or Hausdorff locally left-bounded unital rings \cite{AMDiscrete89}; their 1992 paper concerns simultaneous extension \cite{AMExt92}, while Yunusova \cite{Yunusova18} studied the problem of extending a specified pseudonorm. The inversion-continuity question is also discussed by Shakhmatov \cite{Shakh04}.

\medskip\noindent\textit{Radicals and Hopf operators.}
Montgomery's 1993 question concerns the analogue of Amitsur's radical theorem \cite{Ore58Amitsur} for ordinary polynomial rings in the differential case. The construction uses translations of matrices of homogeneous words in a free algebra, then passes to a quotient and to its subalgebra of constants. In characteristic zero this yields a nonzero differential polynomial algebra that is Jacobson radical over a coefficient algebra without nonzero nil ideals. This also answers Questions~1 and~2 of Smoktunowicz's 2015 preprint negatively \cite{Ore58SmokPreprint} and the characteristic-zero alternative of Question~3 in her published article affirmatively \cite{Ore58Smok}. Finally, Kharchenko asked in 1993 whether an essential multilinear identity with Hopf operators implies an ordinary polynomial identity. We give a Hopf action on an algebra with no ordinary polynomial identity, for which an operator projects onto the scalars; the resulting identity is essential by its two variable-order groups. The construction uses the free Hopf-algebra and bilinear-form machinery originating with Takeuchi and Bichon \cite{seat4Takeuchi,seat4Bichon}.

\section[Polynomial values in nuclei (D1.59)]{Polynomial values in nuclei}
\label{sec:nuc59}

Write $(a,b,c)=(ab)c-a(bc)$ for the associator. A right alternative ring satisfies $(a,b,b)=0$; in the convention of Zhevlakov, Slin'ko, Shestakov and Shirshov \cite[Ch.~16, \S1]{ZSSS82nuc}, one also requires the right Moufang identity
\begin{equation}\label{eq:nuc59-moufang}
 ((ab)c)b=a((bc)b).
\end{equation}
Both conventions are covered below. For a ring $A$, put
\[
\begin{aligned}
 N_r(A)&=\{v:(x,y,v)=0\text{ for all }x,y\in A\},\\
 N_\ell(A)&=\{v:(v,x,y)=0\text{ for all }x,y\in A\},\\
 V(A)&=\{v:(x,x,v)=0\text{ for all }x\in A\}.
\end{aligned}
\]
These are the right, left and alternative nuclei, respectively; see \cite{KS92nuc}. Zhevlakov asked \cite[p.~8]{dn}, separately for each of the three sets, whether it contains all values of some nonidentity polynomial on right alternative rings. Ring polynomials have integer coefficients, arbitrary bracketings and no constant term. The same question makes sense for algebras over a fixed commutative unital ring $k$, using coefficients in $k$.

\begin{theorem}\label{thm:nuc59}
Let $f$ be a polynomial which is not an identity of the right alternative $k$-algebras. There is a value of $f$ in such an algebra which belongs to none of $N_r,N_\ell,V$. The assertion holds also with the strong convention throughout.
\end{theorem}

\begin{proof}
Choose an algebra and a tuple at which $f$ has a nonzero value $a$. We may put this algebra inside a unital algebra $A$ satisfying the same right alternative laws. Indeed, the usual unitization replaces an algebra $B$ by $k1\oplus B$ and distributes multiplication with $1$ as identity. Its associator vanishes whenever an argument is $1$, so right alternativity is preserved. For the strong convention, set $F(x,y,z)=((xy)z)y-x((yz)y)$. This expression is linear in $x,z$, with $F(1,y,z)=0$ and $F(x,y,1)=(x,y,y)=0$. Replacing $y$ by $y+s1$ adds
\[
 s\big((x,y,z)+(x,z,y)\big)=0,
\]
by expanding $(x,y+z,y+z)=0$; the coefficient of $s^2$ is zero. This proves the unitization claim over any $k$.

Let $R_b:A\to A$ be $t\mapsto tb$. Give
$E=A\oplus\operatorname{End}_k(A)\oplus A$ the multiplication
\[
 (b,T,u)(c,S,v)=(bc,\;T\circ R_c,\; S(b)).
\]
This is bilinear and embeds $A$ by $b\mapsto(b,0,0)$. For $p=(b,T,u)$, $q=(c,S,v)$ and $r=(d,L,w)$, the two products $(pq)r$ and $p(qr)$ have difference
\[
 (p,q,r)=\big((b,c,d),\; T\circ(R_c\circ R_d-R_{cd}),\; L(bc)-S(bd)\big).
\]
Setting $r=q$ gives zero: the second entry vanishes because $(tc)c=t(c^2)$ for every $t\in A$. If $A$ satisfies \eqref{eq:nuc59-moufang}, then $R_c\circ R_d\circ R_c=R_{(cd)c}$ by that identity applied to every $t\in A$. Explicitly,
\[
\begin{aligned}
 ((pq)r)q&=\big(((bc)d)c,\;T\circ R_c\circ R_d\circ R_c,\;S((bc)d)\big),\\
 p((qr)q)&=\big(b((cd)c),\;T\circ R_{(cd)c},\;(S\circ R_d\circ R_c)(b)\big).
\end{aligned}
\]
Thus $E$ also satisfies the strong law when required.

The embedded tuple has value $z=(a,0,0)$. Take $e=(1_A,0,0)$ and $m=(0,\mathrm{id}_A,0)$. The associator formula gives
\[
 (e,m,z)=(z,m,e)=(e+m,e+m,z)=(0,0,-a).
\]
Indeed the respective third entries are $-1_Aa,-a1_A,-1_Aa$. All first entries vanish; the only possibly nonzero second entry, in the last associator, is $R_{1_A}\circ R_a-R_a=0$. These three evaluations exclude $z$ from $N_r(E)$, $N_\ell(E)$ and $V(E)$, respectively.
\end{proof}

In a language with an identity element, subtract the scalar constant term of $f$ and apply the same proof to its nonconstant part. Unitize $E$ externally, then add back the scalar times the new unit. It changes none of the three associators. Hence in this language the universally nucleus-valued polynomials are precisely the polynomials identically equal to scalar constants.

Murakami, Pchelintsev and Shashkov \cite[Theorem~3]{MPS22nuc} treated a two-variable element outside the associator ideal in the free right alternative algebra on three generators. The construction above also gives a fixed-rank statement for arbitrary nonzero $f$ in $n$ free generators: $(t,t,f)$ is nonzero in the free algebra on $n+1$ generators, by evaluating $t$ at $e+m$. For the left nucleus take two new generators $s,t$ and evaluate $(f,s,t)$ at $s=m,t=e$.

\section[Associative factors and solvability (D1.60, D1.162)]{Associative factors and solvability}
\label{sec:series60}
Zhevlakov \cite[p.~8]{dn} asked whether every right alternative ring on two generators has a finite normal series with associative factors. A normal series here is a chain $R=J_0\supseteq J_1\supseteq\cdots\supseteq J_m=0$ in which $J_{i+1}$ is a two-sided ideal of $J_i$. Shirshov \cite[p.~18]{dn} asked whether every finitely generated right alternative nil ring of bounded index is solvable. Mikheev constructed a simple right alternative nil ring satisfying $x^3=0$ \cite{Mik77series}. His ring has no maximal proper right ideal \cite[Proposition~2, p.~708]{Mik77series}; it cannot be finitely generated. Indeed, the union of a chain of proper right ideals cannot contain a finite set of ring generators, since one member of the chain would then contain them all. Zorn's lemma would therefore give a maximal proper right ideal. The ring below has two generators.

\begin{theorem}\label{thm:series60}
There is a two-generated right alternative ring of characteristic three which satisfies the right Moufang law and has no finite normal series with associative factors.
\end{theorem}

\begin{proof}
Let $k=\mathbb F_3$ and let $G$ be the exterior algebra over $k$ on $\theta_0,\theta_1,\ldots$. Its basis consists of the products of distinct generators in increasing order, including $1$. Write $G_0,G_1$ for the even and odd parts. Even coefficients commute with all coefficients; odd coefficients anticommute and have square zero. The endomorphism $\tau$ given by $\tau(\theta_j)=\theta_{j+1}$ shifts basis monomials injectively.

Use two labelled copies $A(G_0),B(G_0)$ and three labelled copies $X(G_1),U(G_1),V(G_1)$, and form their vector space direct sum $C$. The following table defines the product by bilinearity; omitted products are zero:
\begin{equation}\label{eq:series60table}
\begin{aligned}
 A(P)X(Q)&=U(PQ), & B(P)X(Q)&=V(PQ),\\
 U(P)X(Q)&=A(PQ), & V(P)X(Q)&=-B(PQ),\\
 A(P)V(Q)&=X(\tau(PQ)), & V(P)A(Q)&=-X(\tau(PQ)),\\
 B(P)U(Q)&=-X(\tau(PQ)), & U(P)B(Q)&=X(\tau(PQ)).
\end{aligned}
\end{equation}
The labels prescribe the parities in each entry. The signs and the shift in the last two rows come from the cyclic table of Pchelintsev and Shashkov \cite[\S6.1]{PS21series}. Here the coefficients are exterior monomials and the shift is unilateral.

To check the identities on arbitrary elements, use the coordinate order $A,B,U,V;X$. Write an element as $(n,q)$, where $n=(a,b,u,v)$ and $q$ is odd. For $m=(c,d,s,h)$ set
\[
 L(n)=(u,-v,a,b),\qquad H(n,m)=ah-vc-bs+ud.
\]
Then \eqref{eq:series60table} reads
\[
 (n,q)(m,t)=(L(n)t,\,\tau H(n,m)),
\]
where multiplication by $t$ is entrywise on the right. If $p=(n,q)$ and $z=(m,t)$, the first four entries of $(pz)z$ vanish since $L(L(n)t)t=L^2(n)t^2=0$. Those of $p(z^2)$ vanish since $H(m,m)=ch-hc-ds+sd=0$. The two last entries are equal: after moving $t$ to the right,
\[
\begin{aligned}
 H(L(n)t,m)&=(ut)h-(bt)c+(vt)s+(at)d\\
            &=(-uh-vs-bc+ad)t,\\
 H(n,L(m)t)&=a(dt)-v(st)-b(ct)+u(-ht)\\
            &=(-uh-vs-bc+ad)t .
\end{aligned}
\]
Applying $\tau$ proves $(pz)z=p(z^2)$.

Right alternativity gives the additional right Moufang law over $k$. In fact, write $R_a(z)=za$, with composition in function order. Polarization gives $R_aR_b+R_bR_a=R_{ab+ba}$ and $R_a^2=R_{a^2}$. Thus
\[
\begin{aligned}
 2R_aR_bR_a
 &=(R_aR_b+R_bR_a)R_a+R_a(R_aR_b+R_bR_a)
     -(R_a^2R_b+R_bR_a^2)\\
 &=R_{(ab+ba)a+a(ab+ba)-(a^2)b-b(a^2)}
  =2R_{(ab)a}.
\end{aligned}
\]
Here $(ba)a=b(a^2)$, and $(a^2)b+(ab)a=a(ab)+a(ba)$ by polarization. Dividing by $2$ and evaluating on $z$ gives $((za)b)a=z((ab)a)$.

Let $R$ be the subring of $C$ generated by $x=A(1)+X(\theta_0)$ and $y=B(1)$. Since $k=\mathbb F_3$, every additive subgroup of $C$ is a $k$-subspace. The table gives
\[
 yx=V(\theta_0),\qquad (yx)x=-X(\theta_1),\qquad
 (xX(Q))y=U(Q)y=X(\tau Q).
\]
In the second equality the only other term is $-B(\theta_0^2)=0$. Consequently $X(\theta_j)\in R$ for all $j\ge1$. In fact the minimum number of generators is two: projecting onto the constant coefficients of $A$ and $B$ maps $R$ onto a two-dimensional zero-product algebra. This is a homomorphism since the $A$- and $B$-coefficients of every product have positive exterior degree. A single element in the image generates at most a line.

For any ring $S$, let $D(S)$ be the two-sided ideal of $S$ generated by the associators of its elements. Set $I_0=R$ and $I_{r+1}=D(I_r)$. First, for $j\ge1$,
\[
 (x,X(\theta_j),y)=X(\theta_{j+1}),
\]
since $X(\theta_j)y=0$. Thus $I_1$ contains $X(\theta_j)$ for every $j\ge2$. Multiplying these elements on the left by $x,y$ gives $U(\theta_j),V(\theta_j)$. Right multiplication by $X(\theta_l)$ gives $A(\theta_j\theta_l),-B(\theta_j\theta_l)$ for $j,l\ge2$.

Define integers $e_1=2$, $o_1=1$ and
\[
 o_{r+1}=2e_r+o_r,\qquad e_{r+1}=e_r+o_{r+1}+o_r.
\]
The $e_r$ are even and the $o_r$ odd. We prove the following statements together for every $r\ge1$, using monomials whose indices are all at least $r+1$:
\begin{itemize}
\item $I_r$ contains $A(P)$ and $B(P)$ for every basis monomial $P$ of degree $e_r$;
\item $I_r$ contains $X(Q)$ for every basis monomial $Q$ of degree $o_r$.
\end{itemize}
The preceding products establish the case $r=1$. Let $M$ have degree $o_{r+1}$ and indices at least $r+2$. Lower each index by one and split the resulting ordered monomial into blocks $P,Q,T$ of lengths $e_r,o_r,e_r$. By induction $A(P),X(Q),B(T)\in I_r$. Since $X(Q)B(T)=0$, the table gives
\[
 (A(P),X(Q),B(T))=U(PQ)B(T)=X(\tau(PQT))=X(M)\in I_{r+1}.
\]
Next take any monomial on indices at least $r+2$ of degree $e_r+o_{r+1}$ and split it as $PM$ in those lengths. Left multiplication of $X(M)\in I_{r+1}$ by $A(P),B(P)\in I_r$ gives $U(PM),V(PM)\in I_{r+1}$. For a monomial of degree $e_{r+1}$ on the same tail, split off in addition a final block $Q$ of length $o_r$. Right multiplication by $X(Q)\in I_r$ gives $A(PMQ),-B(PMQ)\in I_{r+1}$. Both multiplications use only that $I_{r+1}$ is an ideal of $I_r$. This completes the induction. Each infinite tail supplies distinct indices for a monomial of degree $o_r$, so $I_r\ne0$ for every $r$.

Suppose a normal series $R=J_0\supseteq\cdots\supseteq J_m=0$ has associative factors. Starting with $I_0=J_0$, assume $I_r\subseteq J_r$. All associators of $I_r$ vanish in $J_r/J_{r+1}$ and hence belong to $I_r\cap J_{r+1}$. This intersection is an ideal of $I_r$, so $I_{r+1}\subseteq J_{r+1}$. At $r=m$ this would give $I_m=0$.
\end{proof}

\begin{corollary}\label{cor:nil162}
There is a two-generated nonsolvable right alternative nil ring of bounded index three.
\end{corollary}
\begin{proof}
Use the same $R$. For $p=(n,q)\in C$ the product formula gives $p^2=(L(n)q,0)$. In $(p^2)p$ the first four entries are $L^2(n)q^2=0$; the last one is $\tau H(L(n)q,n)$, where
\[
 H(L(n)q,n)=(-uv-vu-ba+ab)q=0.
\]
Right alternativity also gives $p(p^2)=0$ and $(p^2)(p^2)=((p^2)p)p=0$. Hence every product of three or more copies of $p$, with any bracketing, is zero: the degree-three products vanish, the only additional split in degree four is $2+2$, and every split in higher degree has a factor of degree at least three. The bound is attained since $x^2=U(\theta_0)\ne0$.

For a ring $S$, let $S^2$ be the additive subgroup spanned by products. This is an ideal of $S$: multiplying a generator $ab$ on either side gives another product of two elements of $S$. It contains every associator, so $D(S)\subseteq S^2$. With $R^{(0)}=R$ and $R^{(r+1)}=(R^{(r)})^2$, induction gives $I_r\subseteq R^{(r)}$. The nonvanishing of all $I_r$ rules out solvability.
\end{proof}

The normal-series counterexample also has a unital form. In the unitization $k1\oplus R$, the two elements $1+x$ and $y$ generate $1$, because $(1+x)^3=1$ in characteristic three; hence they generate $x,y$ and the entire ring. Right alternativity and the right Moufang law persist by the unitization calculation in Section~\ref{sec:nuc59}. Intersecting a normal series there with $R$ gives a normal series in $R$, each of whose factors embeds in the corresponding factor of the original series.

\section[The commutator ideal of the nucleus (D1.125)]{The commutator ideal of the nucleus}
\label{sec:slater}
For a ring $A$ with bilinear multiplication write $[x,y]=xy-yx$ and
$(x,y,z)=(xy)z-x(yz)$. In an alternative ring the associator is alternating:
linearizing $(x,x,y)=(y,x,x)=0$ gives the two adjacent interchanges.
Its nucleus is $N(A)=\{n:(n,A,A)=0\}$; alternation makes the three
positions equivalent. Slater distinguished the ideal generated by
$[N(A),A]$ from the additive subgroup $[N(A),A]$ itself.
His 20-dimensional example for general alternative algebras leaves the
free-ring case open \cite[\S\S8--9]{s2Slater}. The three-generator free case is positive
\cite[p.~15]{dn}. For the obstruction in higher rank we use a polynomial
of Hentzel and Peresi, who computed nuclear elements of degree six modulo
$103$ \cite[Theorem 1.4(i)]{s2HP}.

\begin{theorem}\label{thm:slater}
In the free alternative ring on eight generators over $\mathbb Z$, the
two-sided ideal generated by $[N(A),A]$ is not contained in $N(A)$.
The same holds in every larger free rank and for the free alternative
algebra over $\mathbb Q$.
\end{theorem}

Write $[p,q,r,s]=[[[p,q],r],s]$ and let $h(a;b,c,d,e)$ be the
unnormalized alternation in $b,c,d,e$ of
\begin{align*}
 &\bigl(3[a,b,a,c]+[a,b,c,a]+2[b,c,a,a]\bigr)[d,e]\\
 &\hspace{28mm}-\bigl(2[a,b,c,d]+4[b,c,a,d]\bigr)[a,e].
\end{align*}
This is precisely \cite[(1--6)]{s2HP}.

\begin{lemma}\label{lem:s2hn}
In every alternative $\mathbb Q$-algebra, $(h,u,v)=0$ identically.
In the ordinary free alternative algebra on $a,b,c,d,e,x,y,z$ over
$\mathbb Q$, the element $([h,a]x,y,z)$ is nonzero.
\end{lemma}

\begin{proof}
For homogeneous variables write $|u|\in\{0,1\}$ for parity. Use the two
signed linear relations
\begin{equation}\label{eq:s2alt}
 (u,v,w)+(-1)^{|u||v|}(v,u,w)=0,\qquad
 (u,v,w)+(-1)^{|v||w|}(u,w,v)=0 .
\end{equation}
If $A$ is an ordinary alternative algebra and $E$ an exterior algebra,
$A\otimes E$, with componentwise products and the exterior grading,
satisfies these relations: transposing two exterior factors cancels
the indicated sign, and the remaining ordinary associators cancel.
Conversely, if $S$ satisfies \eqref{eq:s2alt}, the ordinary subalgebra
$S_0\otimes E_0\oplus S_1\otimes E_1$ of the componentwise tensor
product is alternative in characteristic zero. On three homogeneous
simple tensors the two signs again cancel; bilinearity gives the result.

First take one even letter $A_0$ and two odd letters $X,Y$. In the
displayed summand defining $h$, before alternation, put
$a=A_0$ and $b=c=d=e=X$, using the bracket
$uv-(-1)^{|u||v|}vu$. Call the result $H$.
The first calculation below reduces $(H,Y,Y)$ to zero using
\eqref{eq:s2alt} over $\mathbb Q$. For ordinary inputs $b_1,\ldots,b_4,u,v$,
substitute $X=\sum_{i=1}^4 b_i\otimes\epsilon_i$,
$Y=u\otimes\epsilon_5+v\otimes\epsilon_6$ and $A_0=a\otimes1$.
Reversing the two operands in a signed bracket reorders their tags
with exactly its sign. In each of the five initial bracket products,
the four odd slots, read from left to right, are $b,c,d,e$.
Thus the coefficient of $\epsilon_1\cdots\epsilon_4$ in $H$ is the
ordinary $h$. The coefficient of $\epsilon_1\cdots\epsilon_6$ in
$(H,Y,Y)$ is $(h,u,v)-(h,v,u)=2(h,u,v)$.

For the second calculation take the free algebra on an even $A_0$ and an
odd $X$ subject to \eqref{eq:s2alt}. Set to zero the components outside
the box of bidegrees at most $(2,8)$. This is an ideal since the
grading is nonnegative. Write $E$ for the exterior algebra on eight
generators and take the following ordinary inputs in the matching-parity
subalgebra:
\[
 (b,c,d,e,x,y,z)=(X\otimes\epsilon_1,\ldots,X\otimes\epsilon_7),
 \qquad a=A_0\otimes1+X\otimes\epsilon_8 .
\]
The second calculation gives a nonzero $\epsilon_1\cdots\epsilon_8$
coefficient for $([h,a]x,y,z)$. Here $h$ is evaluated with all 24 signs,
and $a$ in $[h,a]$ is the same input used in $h$. Nonzero evaluation
in this ordinary alternative algebra proves the nonidentity.

Here are the quotient computation and the two tests, using SageMath
in Python mode. In degree $g$ the trial coordinates are all products
of the previously constructed basis elements in degrees $p$ and $g-p$.
For each triple of smaller degrees we expand both rows of
\eqref{eq:s2alt} using the known products. Echelon reduction gives the
normal form of each trial product in the nonpivot coordinates. This
computes precisely the required quotient: a relation with an
outer multiplication has already vanished in one of its two factors;
the remaining relations have an associator at the root and are spanned
by the two rows on basis triples. This proves the assertion by
induction on total degree. Reversed copies of the same signed row may
be omitted. The index order on the coordinates has no mathematical
significance. The two final assertions test respectively a zero vector
and a nonzero coordinate in the indicated exterior degree.
\end{proof}

\begin{lstlisting}
# sage -python altquot.py; requires SageMath, uses arithmetic over QQ.
from sage.all import QQ, matrix, vector
from itertools import product, permutations

def combine(*pairs):          # sparse linear combination
    d = {}
    for c, v in pairs:
        for i, a in v.items():
            d[i] = d.get(i, 0) + c*a
    return {i:a for i,a in d.items() if a}

def quotient(box, odd):
    r = len(box)
    G = sorted(product(*(range(n+1) for n in box)), key=sum)
    def minus(p,q): return tuple(a-b for a,b in zip(p,q))
    def inside(p,q): return all(a<=b for a,b in zip(p,q))
    B, T, par, gens = {}, {}, [], [None]*r
    def shared(p):
        return [q for q in B if inside(q,p) and minus(p,q) in B]
    for g in G[1:]:
        if sum(g)==1:
            i=len(par); k=g.index(1); B[g]=[i]
            gens[k]={i:1}; par.append(odd[k]); continue
        pairs=[(i,j) for p in shared(g)
               for i in B[p] for j in B[minus(g,p)]]
        pos={v:i for i,v in enumerate(pairs)}
        def asso(i,j,k):
            u={pos[t,k]:a for t,a in T[i,j].items()}
            v={pos[i,t]:a for t,a in T[j,k].items()}
            return combine((1,u),(-1,v))
        rows=[]
        for p in B:
            if not inside(p,g): continue
            rest=minus(g,p)
            for q in shared(rest):
                for i,j,k in product(B[p],B[q],B[minus(rest,q)]):
                    u=asso(i,j,k)
                    if i<=j:
                        s=(-1)**(par[i]*par[j])
                        v=combine((1,u),(s,asso(j,i,k)))
                        if v: rows.append(v)
                    if j<=k:
                        s=(-1)**(par[j]*par[k])
                        v=combine((1,u),(s,asso(i,k,j)))
                        if v: rows.append(v)
        R=matrix(QQ,len(rows),len(pairs),
                 {(a,i):v for a,row in enumerate(rows)
                          for i,v in row.items()},sparse=True)
        E=R.echelon_form(); piv=list(E.pivots())
        S=set(piv); free=[i for i in range(len(pairs)) if i not in S]
        off=len(par); B[g]=list(range(off,off+len(free)))
        par.extend([sum(x*y for x,y in zip(g,odd))%2]*len(free))
        F=dict(zip(free,B[g]))
        for j,k in F.items(): T[pairs[j]]={k:1}
        for k,j in enumerate(piv):
            T[pairs[j]]={F[t]:-a for t,a in E.row(k).dict().items()
                         if t in F}
    def mul(u,v):
        return combine(*[(a*b,T.get((i,j),{}))
                         for i,a in u.items() for j,b in v.items()])
    return mul,gens,par

def hp(mul,br,a,b,c,d,e):
    def l(x,y,z,t): return br(br(br(x,y),z),t)
    return combine((3,mul(l(a,b,a,c),br(d,e))),
                   (1,mul(l(a,b,c,a),br(d,e))),
                   (2,mul(l(b,c,a,a),br(d,e))),
                   (-2,mul(l(a,b,c,d),br(a,e))),
                   (-4,mul(l(b,c,a,d),br(a,e))))
def ass(m,u,v,w):
    return combine((1,m(m(u,v),w)),(-1,m(u,m(v,w))))
def sign(p):
    return (-1)**sum(a>b for k,a in enumerate(p) for b in p[k+1:])
def check_nucleus():
    m,(a,x,y),p=quotient((2,4,2),(0,1,1))
    def parity(u): return p[next(iter(u))] if u else 0
    def br(u,v):
        s=(-1)**(parity(u)*parity(v))
        return combine((1,m(u,v)),(-s,m(v,u)))
    H=hp(m,br,a,x,x,x,x)
    assert not ass(m,H,y,y)
def envelope(m):
    # Keys (basis index, exterior mask), ordinary tensor product.
    def mul(v,w):
        terms=[]
        for (i,P),a in v.items():
            for (j,Q),b in w.items():
                if P&Q: continue
                n=sum((P>>(k+1)).bit_count() for k in range(8)
                      if Q & (1<<k))
                u=m({i:1},{j:1})
                terms.append(((-1)**n*a*b,
                              {(t,P|Q):d for t,d in u.items()}))
        return combine(*terms)
    return mul
def check_obstruction():
    u,(A,X),p=quotient((2,8),(0,1))
    i,=A; j,=X; m=envelope(u)
    e=[{(j,1<<k):1} for k in range(8)]
    a=combine((1,{(i,0):1}),(1,e[7]))
    def br(v,w): return combine((1,m(v,w)),(-1,m(w,v)))
    h=combine(*[(sign(s),hp(m,br,a,*(e[k] for k in s)))
                for s in permutations(range(4))])
    v=ass(m,m(br(h,a),e[4]),e[5],e[6])
    assert any(z and mask==255 for (_,mask),z in v.items())
if __name__=='__main__':
    check_nucleus()
    check_obstruction()
\end{lstlisting}

\begin{proof}[Proof of Theorem~\ref{thm:slater}]
We pass from the rational identity to a single integral nuclear
polynomial. In the multidegree of $f=(h,u,v)$ there are
$m=C_7\,8!/2!=8\,648\,640$ binary words, where
$C_7=\binom{14}{7}/8=429$. The factor $2!$ accounts for the two
occurrences of $a$. In characteristic zero the alternative laws generate
the same ideal as their multilinearizations. In this multidegree that
ideal is the rational span of integer vectors obtained by substituting
words into a multilinearized law and inserting it into a word context.
Each vector is the sum of at most four signed unit vectors.

Choose $r$ independent such rows spanning their rational row space.
Some $r$ columns give a nonsingular minor with integer determinant
$\Delta$. Since $f$ belongs to the span, Cramer's rule on these columns
expresses $\Delta f$ as an integer linear combination of the rows;
equality on the chosen columns implies equality on all columns by
independence of the minor. Each row has Euclidean norm at most four,
so $1\le |\Delta|\le4^m$. Put $D=(4^m)!$. All the rows used are
actual integral consequences of alternativity, hence $D(h,u,v)=0$
in the free integral ring, and after every substitution of $u,v$.
Thus $n=Dh\in N(A)$. The element $[n,a]x$ lies in the stated ideal,
but $([n,a]x,y,z)$ has nonzero image under the rational evaluation of
Lemma~\ref{lem:s2hn}. Over $\mathbb Q$ the same argument uses $n=h$.
In larger ranks, nuclearity is still a polynomial identity, and
additional generators may be sent to zero in the detecting evaluation.
Unitizing the test algebra preserves every displayed product and
preserves alternativity, so either free-ring convention gives the same
conclusion.
\end{proof}

\section[Cayley left multiplication as a right action (D1.132)]{Cayley left multiplication as a right action}
\label{sec:s2cay}
A \emph{right word} in a marked argument $m$ is
$mR_{u_1}\cdots R_{u_s}$, where the $u_i$ are nonassociative
words in scalar arguments. Right operators act in the written order.
A linear map $a\mapsto\rho_a$ is a right representation of the
variety of alternative algebras if every linear combination of
right words that vanishes for genuine right multiplication in all
alternative algebras also vanishes with $R_u$ replaced by $\rho_u$.
The scalar words $u$ are always evaluated by the original product.
This is the one-sided definition of Slin'ko and Shestakov
\cite[\S1]{s2SS}.

For a Cayley algebra $C$, $mL_a=am$ satisfies the square law
$L_{a^2}=L_a^2$ by left alternativity. In their description of
irreducible right modules for the weaker law, Slin'ko and Shestakov
\cite[Theorems 3.4 and 3.7, p.~575]{s2SS} obtained the action
$m\mapsto m\bar a$. Cayley conjugation takes it to
$\overline{m\bar a}=a\bar m$, hence to $L_a$. They asked whether
this action also satisfies the identities of a right representation of
the alternative variety. Shestakov and Trushina restated the question in
the introduction to \cite{s2ST}. The analogous relation in the one-odd-generator
Malcev envelope follows from Shestakov and Zhukavets
\cite[Sections~2--3, (4)--(10) and (29) with $n=1$]{s2SZ}.
Below we derive the required right polynomial directly from the
alternative laws in \eqref{eq:s2alt} and evaluate it on $L$.

\begin{theorem}\label{thm:s2cay}
Left multiplication in the rational Cayley algebra is not an
alternative right representation. The same holds for the displayed
Cayley table over any field of characteristic different from two
and three.
\end{theorem}

\begin{proof}
For a right action write $D(u,v)=R_uR_v-R_{uv}$. In a formal letter
$x$ put $b=xx$, $c=xb-bx$, and form
\begin{equation}\label{eq:s2right}
 mD(x,b)D(x,c)-2mD(x,x)D(b,c).
\end{equation}
Expand by bilinearity. In each of the sixteen terms replace the
seven occurrences of $x$, in left-to-right leaf order, by
$a_1,\ldots,a_7$; then alternate the seven arguments, without dividing
by $7!$. Denote the resulting ordinary right polynomial by $P$.
Thus $c$ is an instruction for forming two words before labeling,
not the ordinary commutator of an element with its square.

To check the identity, let $m$ be even and $x$ odd. There are
$8C_7=3432$ degree-eight binary words with one $m$ and seven $x$'s.
Let $T$ denote the integer coefficient vector of \eqref{eq:s2right}
in this basis, using actual multiplication for each $R$.
At every subtree $((u v)w)$ in every word, insert either signed
relation \eqref{eq:s2alt}. Discard zero rows and normalize the
sign by the first nonzero entry; the resulting set consists of
$7640$ rows. Its integer span contains $864T$. The listing below
specifies the rows and checks membership in their integer span, not
merely in their rational span. Every row holds in $A\otimes E$ for an
ordinary alternative algebra $A$ by the sign calculation in
Lemma~\ref{lem:s2hn}. Set $x=\sum_{i=1}^7 a_i\otimes\epsilon_i$,
$m=m_0\otimes1$. In the coefficient of $\epsilon_1\cdots\epsilon_7$,
reordering the seven tags gives exactly the permutation sign specified
in $P$. Since $864=2^5 3^3$ is invertible, $P$ is a right identity.

Use the Cayley basis $1,e_1,\ldots,e_7$, with $e_i^2=-1$ and
$e_i e_j=e_k$ along the oriented triples
\[
 (123),\quad(145),\quad(246),\quad(347),\quad
 (176),\quad(257),\quad(365).
\]
Cyclic rotation preserves the sign and reversing two distinct factors
negates it. At $(a_1,\ldots,a_7)=(e_1,\ldots,e_7)$, a scalar
subtree of a right word is evaluated by this table. At a node whose
left branch contains the mark, reverse the two arguments of that one
multiplication for the proposed left action. Summing with the
alternating signs gives the diagonal entries on $1,e_1,\ldots,e_7$:
\[
\begin{array}{c|rr}
                 &1&e_i\ (1\le i\le7)\\ \hline
 \text{ordinary right action}&0&0\\
 \text{left action used on the right}&24192&-3456 .
\end{array}
\]
The entries are the coefficients of the corresponding basis vectors;
there are no off-diagonal entries. As $3456=2^7 3^3$, an imaginary
input detects failure also in characteristic seven.

The following SageMath listing (Python mode) gives both calculations.
In the tree encoding, $0$ is the mark and $1$ an odd scalar leaf.
\end{proof}
\begin{lstlisting}
# sage -python cayley.py
from sage.all import ZZ, matrix, vector
from functools import cache
from itertools import permutations

@cache
def trees(w):
    if len(w)==1: return (w[0],)
    return tuple((u,v) for k in range(1,len(w))
                 for u in trees(w[:k]) for v in trees(w[k:]))
@cache
def odd(t):
    if isinstance(t,int): return t
    return (odd(t[0])+odd(t[1]))%2
def consequences(t):
    if isinstance(t,int): return
    l,r=t
    if isinstance(l,tuple):
        a,b=l; c=r
        for d,e,f,s in [(b,a,c,(-1)**(odd(a)*odd(b))),
                        (a,c,b,(-1)**(odd(b)*odd(c)))]:
            yield [(1,t),(-1,(a,(b,c))),(s,((d,e),f)),
                   (-s,(d,(e,f)))]
    for q in consequences(l): yield [(s,(u,r)) for s,u in q]
    for q in consequences(r): yield [(s,(l,u)) for s,u in q]
def mul(P,Q):
    return [(a*b,(t,u)) for a,t in P for b,u in Q]
def sub(P,Q): return P+[(-a,t) for a,t in Q]
def D(P,U,V): return sub(mul(mul(P,U),V),mul(P,mul(U,V)))
x=[(1,1)]; m=[(1,0)]; b=mul(x,x); c=sub(mul(x,b),mul(b,x))
T=sub(D(D(m,x,b),x,c),[(2*a,t) for a,t in D(D(m,x,x),b,c)])
words=[t for k in range(8)
       for t in trees((1,)*k+(0,)+(1,)*(7-k))]
idx={t:j for j,t in enumerate(words)}
def entries(P):
    d={}
    for s,t in P:
        j=idx[t]; d[j]=d.get(j,0)+s
    return sorted((i,s) for i,s in d.items() if s)
rows=set()
for t in words:
    for P in consequences(t):
        h=entries(P)
        if h:
            sign=1 if h[0][1]>0 else -1
            rows.add(tuple((i,sign*s) for i,s in h))
rows=sorted(rows)
assert (len(words),len(rows),len(entries(T)))==(3432,7640,16)
R=matrix(ZZ,len(rows),len(words),
         {(j,i):s for j,row in enumerate(rows) for i,s in row},
         sparse=True)
v=vector(ZZ,len(words),dict(entries(T)),sparse=True)
assert 864*v in R.row_module()
# Independent ordinary evaluation, no exterior arithmetic.
lines=[(1,2,3),(1,4,5),(2,4,6),(3,4,7),(1,7,6),(2,5,7),(3,6,5)]
F={}
for i in range(8): F[i,0]=F[0,i]=(1,i)
for i in range(1,8): F[i,i]=(-1,0)
for a,b,c in lines:
    for i,j,k in ((a,b,c),(b,c,a),(c,a,b)):
        F[i,j]=(1,k); F[j,i]=(-1,k)
def ev(t,w,i,flip):
    if t==0: return 1,i,True
    if t==1: return 1,next(w),False
    s,a,h=ev(t[0],w,i,flip); r,b,j=ev(t[1],w,i,flip)
    assert not j
    d,c=F[b,a] if flip and h else F[a,b]
    return s*r*d,c,h
out=[[0]*8 for _ in (0,1)]
for w in permutations(range(1,8)):
    eps=(-1)**sum(a>b for k,a in enumerate(w) for b in w[k+1:])
    for a,t in T:
        for f in (0,1):
            for i in range(8):
                s,j,h=ev(t,iter(w),i,f)
                assert h and i==j
                out[f][i]+=eps*a*s
assert out==[[0]*8,[24192]+[-3456]*7]
\end{lstlisting}

\section[Inertial Jordan subalgebras (D2.41)]{Inertial Jordan subalgebras}
\label{sec:inertial-jordan}
Zhelyabin asked whether any two inertial subalgebras of a finite Jordan
algebra over a Henselian local ring are conjugate. The question, recorded
by 1982 \cite[p.~34]{dn}, places no restriction on the residue characteristic. The inertial
conditions used here are that $S$ is separable and unramified and that
$J=S+\operatorname{rad}J$. In
\cite[\S2]{s3zhelyabin} an unramified algebra $S$ over a local ring
$(R,\mathfrak m)$ satisfies
$\operatorname{rad} S=\mathfrak m S$. The general splitting theorem of
\cite[\S4]{s3zhelyabin} assumes that $6$ is a unit. Splitting concerns
existence; here two lifts of the entire radical quotient lie in distinct
automorphism orbits.

\begin{theorem}\label{thm:s3inertial}
Over $R=\mathbb F_3[[u,v,w]]$ there is a unital Jordan algebra $J$,
free of rank $54$ as an $R$-module, containing two nonconjugate inertial
subalgebras isomorphic to $M_3(R)^+$. Each is separable and unramified
and maps onto $J/\operatorname{rad}J$. Even an automorphism of the
underlying Jordan ring cannot carry one to the other.
\end{theorem}

\begin{proof}
Write $k=\mathbb F_3$, $\mathfrak m=(u,v,w)$, $K=\operatorname{Frac}(R)$
and $M_T=M_3(T)$ for any commutative ring $T$.
Completeness of the local ring $R$ implies Hensel's lemma. For matrices,
$I$ denotes the identity, $[a,b]=ab-ba$, $a\circ b=(ab+ba)/2$,
and $M_T^+$ denotes $M_T$ with product $\circ$ when $2$ is a unit.
Set
\[
 q(a)=\tfrac12(\operatorname{tr}(a)I-a),\qquad
 b\times c=\operatorname{adj}(b+c)-\operatorname{adj}(b)
              -\operatorname{adj}(c),
\]
where $\operatorname{adj}$ is the adjugate. On three copies of $M_K$,
distinguished by subscripts $0,1,2$, define a commutative product by
\begin{equation}\label{eq:s3tags}
\begin{array}{lll}
 a_0a'_0=(a\circ a')_0,& a_0 b_1=(q(a)b)_1,& a_0c_2=(c q(a))_2,\\
 b_1c_2=q(bc)_0,& b_1b'_1=\tfrac12(b\times b')_2,&
 c_2c'_2=\tfrac12(c\times c')_1 .
\end{array}
\end{equation}
The unit is $I_0$, since $q(I)=I$. This is the matrix first Tits
construction with parameter $1$ \cite{s3mcc}. A coefficient verification
of its Jordan identity, valid in characteristic three, follows the proof.

Let $D=\operatorname{diag}(0,1,2)$ and let $N$ cyclically permute the
three standard basis vectors. Put $P=uI+vD+wN$ and $f=\det P$.
The coefficient of $u^3$ is $1$, so $P$ is invertible over $K$. Define
\[
 E=(M_R)_0\oplus(fM_R)_1\oplus(fP M_R)_2.
\]
Each summand is free of rank nine, since $fP$ is injective on matrices.
Tag zero preserves both lattices: it acts on tag one from the left and
on tag two from the right. A product of tags one and two lies in
$(f^2\mathfrak m M_R)_0$. A product of two tag-one elements lies in
$(f^2M_R)_2$; written in the tag-two basis its coefficients are in
$fP^{-1}M_R=\operatorname{adj}(P)M_R\subseteq\mathfrak m^2M_R$.
A product of two tag-two elements is in $(f^2\mathfrak m^2M_R)_1$, so its
tag-one coordinates lie in $f\mathfrak m^2M_R$. These inclusions use only
that each adjugate entry is quadratic. Thus $E$ is a subalgebra and the
sum $U$ of its last two tags in $\bar E=E/\mathfrak mE$ is a square-zero
ideal with $\bar E/U=M_k^+$.

Let $J=E\oplus\varepsilon E$ with $\varepsilon^2=0$ and scalar ring $R$.
Projecting to $E$, reducing modulo $\mathfrak m$, and then projecting off
$U$ gives a surjection $\pi:J\to M_k^+$. In $J/\mathfrak mJ$ the kernel
of the induced map is $U+\varepsilon\bar E$; its square is contained in
$\varepsilon U$, which it annihilates. Write $V=U+\varepsilon\bar E$. For $\bar x\in V$ the maps
$L_{\bar x}$ and $L_{\bar x^2}$ take each step of
$\bar E[\varepsilon]/(\varepsilon^2)\supset V\supset\varepsilon U\supset0$
into the next, where $L_y$ denotes Jordan multiplication by $y$.
Thus
\[
 U_{1-\bar x}=2L_{1-\bar x}^2-L_{(1-\bar x)^2}
   =1-2L_{\bar x}+2L_{\bar x}^2-L_{\bar x^2}
\]
is the identity plus a nilpotent operator and is invertible. For every
$x\in\ker\pi$ the determinant of $U_{1-x}$ is therefore a unit in the
local ring $R$. Hence $U_{1-x}$ is invertible on the free module $J$.
By the quadratic-operator criterion for Jordan invertibility
\cite{s3mcc}, $1-x$ is invertible; that is, $\ker\pi$ is a
quasi-regular ideal.

The residue algebra $M_k^+$ is simple. In any Jordan ideal the operation
$X\mapsto U_aX=2a\circ(a\circ X)-a^2\circ X=aXa$ is allowed. Taking
$a=e_{ii}$ extracts $X_{ii}e_{ii}$; polarizing in $e_{ii},e_{jj}$
extracts $X_{ij}e_{ij}+X_{ji}e_{ji}$. If $X_{ij}\ne0$, multiplying this
pair by $e_{ji}$ gives $X_{ij}(e_{ii}+e_{jj})/2$. Thus any nonzero ideal
contains some $e_{ii}$. Its products with $e_{ij},e_{ji}$, then the
products $e_{ij}\circ e_{ji}$, give every matrix unit. The image of a
quasi-regular ideal under a surjection is quasi-regular, whereas the unit
of a nonzero algebra is not quasi-regular.
It follows that $\operatorname{rad}J=\ker\pi$, where the
radical is the largest quasi-regular ideal.

In tag zero take $h=e_{11}$ and the two subalgebras
\[
 S=(M_R)_0,\qquad
 S'=\{(a+\varepsilon[h,a])_0:a\in M_R\}.
\]
The latter is the image of $S$ under matrix conjugation by
$I+\varepsilon h$ inside $M_{R[\varepsilon]/(\varepsilon^2)}^+$.
For each lift the map $\pi$ is reduction $M_R^+\to M_k^+$. Its kernel
is the maximal-ideal multiple of that lift and is its radical by the
same reduction and simplicity argument: for an element of the kernel,
the quadratic operator of $1-x$ reduces to the identity. Both lifts are separable:
the associative matrix algebra is finite free and separable, with
separability element $\sum_i e_{i1}\otimes e_{1i}^{\rm op}$ (its product
is $I$, and $a\otimes1$ and $1\otimes a^{\rm op}$ act equally on it,
as is seen on each matrix unit $a$). Its plus algebra is Jordan
separable by \cite[Example 1.10(1)]{s3bix}. Equivalently, the
finite-module local separability criterion
\cite[Theorem 1.8]{s3bix} applies: the matrix-unit argument above
proves simplicity of the residual algebra after every field extension.
This verifies the inertial conditions for both subalgebras.

We next show that no $R$-derivation $d:E\to E$ restricts on $S$ to
$a\mapsto[h,a]$. Extend a putative $d$ to $K$; the three lattices now
give all three matrix summands. For an element in tag one or tag two
write $d_1$ or $d_2$ for the component of its derivative in that same
tag. Differentiating $a_0b_1$ and projecting to tag one gives
\[
 d_1(q(a)b)=[h,q(a)]b+q(a)d_1(b).
\]
Thus $d_1-L_h$ commutes with every left multiplication by $q(a)$, where
$L_h$ here means ordinary matrix left multiplication. The map $q$ is
bijective: if $a=\operatorname{tr}(a)I$, then taking traces gives
$\operatorname{tr}(a)=0$ in characteristic three. A linear operator
commuting with every left multiplication sends $b$ to $b$ times its
value at $I$. The corresponding tag-two identity is
$d_2(cq(a))=d_2(c)q(a)+c[h,q(a)]$; adding the map $c\mapsto ch$
gives an operator commuting with every right multiplication. Consequently
\[
 d_1(b)=hb+bX,\qquad d_2(c)=-ch+Yc
 \quad (X,Y\in M_K).
\]
Project the derivative of $b_1c_2$ to tag zero. Only $d_1(b),d_2(c)$
contribute on the right; hence
$[h,q(bc)]=q([h,bc]+b(X+Y)c)$.
As $q([h,bc])=[h,q(bc)]$, taking $b=c=I$ gives $Y=-X$.
Since $(I_1)^2=I_2$, differentiating and projecting to tag two gives
\[
 -h-X=\operatorname{tr}(h+X)I-(h+X).
\]
Indeed the term linear in $t$ in $\operatorname{adj}(I+tH)$ is
$\operatorname{tr}(H)I-H$, by multiplying out
$\det(I+tH)(I+tH)^{-1}$ modulo $t^2$. Thus $\operatorname{tr}(h+X)=0$.

Integrality of $d_1(fI)$ gives $X\in M_R$. Integrality of
$d_2(fP)=-fPh-fXP$ gives $XP=PZ$ for some $Z\in M_R$.
In $\mathfrak m/\mathfrak m^2$ compare the coefficients of the
independent classes of $u,v,w$. Writing bars for reduction, we get
\[
 \bar X=\bar Z,\qquad \bar X D=D\bar Z,\qquad \bar X N=N\bar Z.
\]
Commuting with $D$ forces a diagonal matrix, since $0,1,2$ are
distinct; commuting with $N$ makes it scalar. It then has trace zero
in $k$, contrary to $\operatorname{tr}(h)=1$ and
$\operatorname{tr}(h+X)=0$.

Finally, the ideal $\varepsilon J$ is intrinsic. For a central element
$(a,b,c)$ of the generic algebra, the commutator of the two Jordan
multiplications by $s_0,t_0$ kills $(a,b,c)$. Its components, times four,
are $[[s,t],a]$, $[s,t]b$, and $-c[s,t]$, by \eqref{eq:s3tags}.
Set $s=e_{ii}$ and $t=e_{ij}$ for $i\ne j$. All off-diagonal matrix
units commute with $a$, so $a$ is scalar, and they annihilate $b$ on
the left and $c$ on the right, so $b=c=0$. This proves
$Z(E)=RI_0$ after intersection with $E$. Comparing coefficients of
$1,\varepsilon$ in the associators with two arguments from $E$ gives
$Z(J)=(R\oplus\varepsilon R)I_0$. Its nilpotent elements are exactly
$\varepsilon R I_0$, since $R$ is a domain. Their products with $J$
span $\varepsilon J$, so every automorphism preserves $\varepsilon J$.

A conjugator $F$ would induce an automorphism $F_0$ of
$J/\varepsilon J=E$ preserving $S$. Extend $F_0^{-1}$ coefficientwise
to $J$ and compose on the right of $F$. The composite still takes $S$
onto $S'$ and now acts identically modulo $\varepsilon J$.
Even for an abstract ring automorphism $F$, the centers of $S$ and
$S'$ both equal $R I_0$ (matrix conjugation fixes scalar matrices).
Thus $F$ and $F_0$ have identical actions on $R$, and the composite fixes
$R$ pointwise. Restricted to $E$ it has the form $x\mapsto
x+\varepsilon d(x)$ with $d$ an $R$-derivation, by multiplicativity and
$\varepsilon^2=0$. Over any $a\in S$ the unique element of $S'$ with that
residue modulo $\varepsilon J$ is $a+\varepsilon[h,a]$.
This contradicts the derivation obstruction.
\end{proof}

\paragraph{Coefficient verification of \eqref{eq:s3tags}.}
For the homogeneous matrix-unit basis $e_i$ ($0\le i<27$), let
$L_i$ act on row vectors by multiplication by $e_i$, and write
$L_{jk}$ for multiplication by $e_je_k$.
For $x=\sum t_i e_i$ the coefficient of a cubic monomial in the
Jordan identity $[L_x,L_{x^2}]=0$ is the sum of
$[L_i,L_{jk}]$ over the distinct orderings of its three indices.
The following SageMath code tests all $\binom{29}{3}=3654$ coefficients
as matrices over $\mathbb F_3$. In this field $1/2=2$.
{\small
\begin{verbatim}
F = GF(3)
M = MatrixSpace(F,3)
I = M.one()
e = [M([F(i == j) for j in range(9)]) for i in range(9)]
def q(a): return (a.trace()*I-a)*F(2)
def cross(a,b):
    return (a+b).adjugate()-a.adjugate()-b.adjugate()
def entry(i,j):
    s,h = divmod(i,9); t,k = divmod(j,9)
    if s > t: return entry(j,i)
    a,b = e[h],e[k]
    if (s,t)==(0,0): c = (a*b+b*a)*F(2)
    elif (s,t)==(0,1): c = q(a)*b
    elif (s,t)==(0,2): c = b*q(a)
    elif (s,t)==(1,2): c = q(a*b)
    else: c = cross(a,b)*F(2)
    v = [F(0)]*27; h = 9*((s+t)%3)
    v[h:h+9] = c.list()
    return v
from itertools import combinations_with_replacement, permutations
L = [matrix(F,[entry(i,j) for j in range(27)]) for i in range(27)]
O = zero_matrix(F,27)
def op(v): return sum((a*L[h] for h,a in enumerate(v) if a), O)
L2 = [[op(L[i].row(j)) for j in range(27)] for i in range(27)]
assert L[0]+L[4]+L[8] == identity_matrix(F,27)
for m in combinations_with_replacement(range(27),3):
    C = sum((L[i]*L2[j][k] - L2[j][k]*L[i]
             for i,j,k in set(permutations(m))), O)
    assert C == O
\end{verbatim}
}

\section[Varieties generated by a bilinear-form Jordan algebra (D2.95)]{Varieties generated by a bilinear-form Jordan algebra}
\label{sec:s3spin}
A Jordan algebra is \emph{special} if it embeds in $C^+$ for some
associative algebra $C$; a variety is special if every one of its
members is special. The distinction matters because a quotient of a
special algebra need not be special, as in Cohn's work
\cite{s3cohn}. In 1979 Slin'ko asked whether the Jordan algebra of a
symmetric bilinear form generates a special variety
\cite[p.~344]{s3slinko}. The characteristic-zero and finite-field
cases have affirmative answers, due to Sverchkov and Isaev,
respectively \cite[p.~45]{dn}; see also \cite{s3sverchkov}. We take the ground field infinite of characteristic three.
This characteristic is excluded in the matrix-algebra argument of
\cite[Lemma~3]{s3slinko}.

\begin{theorem}\label{thm:s3spin}
Let $F$ be an infinite field of characteristic three. The variety
generated by the Jordan algebra of the dot product on $F^2$ contains a
three-generated, $20$-dimensional nilpotent algebra which is not special.
In the language with an identity it contains a $21$-dimensional unital
algebra which is not special.
\end{theorem}

\begin{proof}
In coordinates on $B=F1\oplus F^2$ the Jordan product is
\[
 (a,b,c)\circ(d,e,f)=(ad+be+cf,\; ae+bd,\; af+cd).
\]
Indeed $1$, $\operatorname{diag}(1,-1)$ and $e_{12}+e_{21}$ in
$M_2(F)^+$ realize these three basis vectors: the latter two
anticommute as matrices and square to $1$. Thus $B$ itself is special.

Put $D=F[r,s,t]/(r^3,s^3,t^2)$ and $E=(B\times B)\otimes_F D$.
The evaluation maps at points of $F^3$ embed
$(B\times B)\otimes_F F[r,s,t]$ in a product of copies of $B\times B$.
In fact, if each of its six coordinate polynomials vanishes on $F^3$,
then each polynomial is zero by successive univariate interpolation.
Reducing the coefficients modulo $(r^3,s^3,t^2)$ proves that $E$ lies
in the variety of $B$, using closure under products, subalgebras, and
homomorphic images.

Take $x=rX$, $y=sY$, $z=tZ$ in $E$, where the pairs are
\[
 \begin{array}{c|cc}
      &\text{first copy of }B&\text{second copy of }B\\\hline
 X&(1,1,0)&(0,1,0)\\
 Y&(1,0,1)&(1,1,1)\\
 Z&(2,1,0)&(0,1,1).
 \end{array}
\]
Let $A$ be the nonunital subalgebra they generate, let $g=x\circ y$,
and let $H$ be the Jordan ideal of $A$ generated by $g$. The quotient
$A/H$ lies in the same variety. All words of length six in $A$ vanish
because the largest monomial degree in $D$ is five.

We claim that
\[
 w=(x^2\circ z)\circ y^2-(y^2\circ z)\circ x^2
\]
survives in $A/H$. The monomial basis of $D$ gives a direct
multigrading. The ideal $H$ is the span of words with a distinguished
occurrence of the product $g$: this span is closed under multiplication
by $A$, and each such word is in every ideal containing $g$.
In degree $(2,2,1)$ contracting the marked occurrence leaves four
letters $g,x,y,z$, once each. Hence the indicated part of $H$ is spanned
by the following fifteen trees: three splittings into two pairs and,
for each of four outermost letters, three ways to multiply the other
three. This enumeration allows another, unmarked, occurrence of $xy$.

For a vector $(a,b,c)\in B$ put $\ell(a,b,c)=2a+2b+c$.
On $r^2s^2t(B\times B)$ use the functional
$r^2s^2t(P,Q)\mapsto\ell(P)-\ell(Q)$.
The table gives $\ell(P)=\ell(Q)$ for each marked tree; entries are in
$\mathbb F_3$, and juxtaposition in the table means the Jordan product.
\[
\begin{array}{ccc|ccc}
\multicolumn{3}{c|}{\text{trees}}&\multicolumn{3}{c}{\text{common values}}\\
(gx)(yz)&(gy)(xz)&(gz)(xy)&1&0&0\\
((gx)y)z&((gy)x)z&((xy)g)z&0&1&1\\
((gx)z)y&((gz)x)y&((xz)g)y&0&0&0\\
((gy)z)x&((gz)y)x&((yz)g)x&1&1&0\\
((xy)z)g&((xz)y)g&((yz)x)g&0&0&0
\end{array}
\]
For example, the coefficients of $g$ in the two copies are $(1,1,1)$
and $(1,1,0)$; the pairs for $gx$ and $yz$ are
$((2,2,1),(1,1,0))$ and $((2,1,2),(2,1,1))$, respectively. Their
product is $((2,0,0),(0,0,1))$, giving the first entry $1$ on each
side.
The coefficient of $w$ is $((0,0,1),(0,0,0))$, on which the
functional takes value $1$. Thus $w\notin H$.

In any homomorphism from $A/H$ to $C^+$ denote the images of $x,y,z$
by $p,q,h$. As $p\circ q=0$, one has $pq=-qp$ in the associative
algebra $C$. Hence $p^2q=qp^2$ and $[p^2,q^2]=0$.
For any three elements $a,b,h$ of $C$ expansion gives
\[
 4\big((a\circ h)\circ b-(b\circ h)\circ a\big)
 =h(ab-ba)-(ab-ba)h .
\]
Setting $a=p^2$ and $b=q^2$ shows that every such homomorphism kills
$w$. Consequently $A/H$ is not special. In the unital language take
$F1+A\subset E$ instead of $A$. The sum is direct by degree and $H$
is still precisely the ideal generated by $g$, since multiplication
by the adjoined identity leaves every element fixed. An embedding of
$(F1+A)/H$ in $C^+$ would restrict to an embedding of $A/H$.

For the dimensions it suffices to work in the prime field: the ranks
of matrices with entries in $\mathbb F_3$ do not change over $F$.
In each multidegree $d$ take for $A_d$ the span of the prescribed
generators of degree $d$ and all products $A_iA_j$ with $i+j=d$ and
$i,j\ne0$. For $H_d$ use the prescribed relation $g$ at $(1,1,0)$
and all products $A_iH_j$. Induction on total degree gives the
respective homogeneous pieces, since any nontrivial word splits into
two shorter words at its root. The table records the sums of their
dimensions in each total degree.
\[
\begin{array}{c|rrrrr|r}
 \text{degree}&1&2&3&4&5&\text{total}\\\hline
 A&3&5&11&13&6&38\\
 H&0&1&3&9&5&18\\
 A/H&3&4&8&4&1&20
\end{array}
\]
Here is the complete SageMath computation of the graded spaces, together
with the test of the separating functional. Each vector is the coefficient
of its multidegree monomial.
{\small
\begin{verbatim}
from itertools import product
F = GF(3)
V = VectorSpace(F,6)
def m(A,B):
    def h(P,Q):
        a,b,c=P; d,e,f=Q
        return [a*d+b*e+c*f,a*e+b*d,a*f+c*d]
    return V(h(A[:3],B[:3])+h(A[3:],B[3:]))
X=V([1,1,0,0,1,0]); Y=V([1,0,1,1,1,1]); Z=V([2,1,0,0,1,1])
d0=(1,0,0); d1=(0,1,0); d2=(0,0,1)
gen={d0:[X],d1:[Y],d2:[Z]}
degs=sorted((d for d in product(range(3),range(3),range(2))
             if any(d)),key=sum)
R={}; H={}
for d in degs:
    U=list(gen.get(d,[]))
    W=[m(X,Y)] if d==(1,1,0) else []
    for a in R:
        b=tuple(t-i for t,i in zip(d,a))
        if b not in R: continue
        U.extend(m(p,q) for p in R[a] for q in R[b])
        W.extend(m(p,q) for p in R[a] for q in H[b])
    R[d]=list(V.subspace(U).basis())
    H[d]=list(V.subspace(W).basis())
assert sum(map(len,R.values()))==38 and sum(map(len,H.values()))==18
w=m(m(m(X,X),Z),m(Y,Y))-m(m(m(Y,Y),Z),m(X,X))
def ell(a): return 2*a[0]+2*a[1]+a[2]-2*a[3]-2*a[4]-a[5]
assert all(ell(a)==0 for a in H[(2,2,1)]) and ell(w)==1
\end{verbatim}
}
The unit adds exactly one dimension.
\end{proof}

\begin{corollary}\label{cor:s3spin}
Over every infinite field $F$ of characteristic three, the variety
generated by the spin algebra $F1\oplus V$ of any nondegenerate
symmetric bilinear form on a space $V$ of dimension at least two is
not special. In particular this holds for the variety of $M_2(F)^+$.
\end{corollary}
\begin{proof}
Write $\beta$ for the form. Some vector $v$ has $\beta(v,v)\ne0$:
otherwise polarization in characteristic different from two gives
$\beta=0$. Write $V=Fv\oplus v^\perp$ using the projection with
coefficient $\beta(v,-)/\beta(v,v)$. The nonzero orthogonal complement
is nondegenerate and contains a vector with nonzero square by the same
argument. The two vectors give a three-dimensional spin subalgebra $B'$.
Over an algebraic closure its diagonal binary form is isometric to
the dot product by rescaling the two diagonal vectors. A polynomial
identity of $B'$ corresponds, on writing its variables in coordinates,
to vanishing of ordinary coefficient polynomials. Since $F$ is infinite,
vanishing on all $F$-tuples is equivalent to the polynomials being zero;
the same test holds after scalar extension. Thus $B'$ and $B$ satisfy
exactly the same identities over $F$, including identities with unit
if present, and generate the same variety. Apply
Theorem~\ref{thm:s3spin} and inclusion of the variety of a subalgebra
in that of its containing algebra. For $M_2(F)^+$ use the displayed
symmetric-matrix realization of $B$.
\end{proof}

\section[Identities of the split Cayley algebra (D2.111)]{Identities of the split Cayley algebra}
\label{sec:filippov-cayley}
Let \(k\) be a field of characteristic zero. Write \(A\) for the free
alternative \(k\)-algebra on a set of generators. Thus the
associator \((a,b,c)=(ab)c-a(bc)\) in \(A\) satisfies
\((a,a,b)=(b,a,a)=0\), and any assignment of the generators to an
alternative algebra extends uniquely to a homomorphism. For an alternative
\(k\)-algebra \(C\), let \(I_C\subseteq A\) be the intersection of the
kernels of all evaluations \(A\to C\). It is the ideal of polynomial
identities of \(C\) in \(A\). Filippov asked whether \(I_C\) is associative
when \(C\) is the split eight-dimensional Cayley--Dickson algebra. This
question, recorded by 1982, concerns the multiplication \emph{within}
\(I_C\): all three entries of the associator must be identities.
For rank three Il'tyakov proved that this ideal is associative
\cite[Corollary~3]{seat4Iltyakov}. The answer changes at higher rank.

\begin{theorem}\label{thm:filippov-cayley}
Over every field of characteristic zero, the ideal of identities of the
split Cayley algebra in a free alternative algebra on at least \(27\)
generators is nonassociative.
\end{theorem}

\begin{proof}
We first construct an ordinary alternative algebra in which to evaluate
the associator. Take the four-dimensional graded \(k\)-algebra \(S\)
with even basis \(1,u\), odd basis \(v,w\), unit \(1\), and the following
nonzero products among \(u,v,w\):
\[
 vv=1,\qquad vu=w,\qquad uv=-2w,\qquad wv=-u .
\]
This is the split null extension coming from Pisarenko's superbimodule
\cite{seat4Pisarenko}; the formulas in
\cite[Remark~2.1 of the preprint]{s2ST} give this table at
\((\lambda,\mu)=(1/2,-1/2)\).
The subspace \(ku+kw\) is a square-zero ideal. A basis triple involving
\(1\) or at least two members of this ideal has zero associator.
Also \((v,v,v)=0\). The six remaining values are
\begin{align*}
 (u,v,v)&=(-2w)v-u=u,&
 (v,u,v)&=wv-v(-2w)=-u,&
 (v,v,u)&=u-vw=u,\\
 (w,v,v)&=(-u)v-w=w,&
 (v,w,v)&=-v(-u)=w,&
 (v,v,w)&=w-v(vw)=w .
\end{align*}
Consequently on homogeneous elements of \(S\) the associator picks up
the factor \(-(-1)^{|a||b|}\) when adjacent arguments \(a,b\) are
interchanged, where \(|a|\) denotes parity.

Let \(\Lambda\) be the exterior algebra on \(e_1,\ldots,e_{27}\),
graded by parity of exterior degree. In the ordinary tensor product
\(S\otimes_k\Lambda\) the subspace
\[
 D=(S_{\bar0}\otimes\Lambda_{\bar0})
      \oplus(S_{\bar1}\otimes\Lambda_{\bar1})
\]
is closed under multiplication. Its associator on homogeneous tensors is
\((a,b,c)\otimes\alpha\beta\gamma\), where the three exterior factors
have the parities of the corresponding \(S\)-factors. Swapping adjacent
arguments therefore introduces the parity sign twice and leaves a minus
sign. Trilinearity and \(2\ne0\) imply \((d,d,d')=(d',d,d)=0\) in
\(D\); thus \(D\) is alternative.

Put \(p_i=x_{2i-1}x_{2i}\) for \(1\le i\le4\). Alternate the bracketed
word \(t=((p_1p_2)(p_3p_4))x_9\) in all nine variables:
\[
 f(x_1,\ldots,x_9)=\sum_{\sigma\in S_9}\operatorname{sgn}(\sigma)
        t(x_{\sigma(1)},\ldots,x_{\sigma(9)}).
\]
The nine inputs in \(C\) are linearly dependent. If an input is written
as a linear combination of the others, multilinearity expresses its
value under \(f\) as a sum of terms with a repeated input, each zero
by alternation. Hence \(f\) is an identity of \(C\).
For \(s=0,1,2\) set \(f_s=f(x_{9s+1},\ldots,x_{9s+9})\). These three
elements of \(A\) all belong to \(I_C\).

Evaluate \(x_i\) at \(X\otimes e_i\), where \(X=v+w\); any remaining
generators may be sent to zero. Since \(X^2=1-u\) and \(u^2=0\), the
four pair products give \(1-u\), their two products give \(1-2u\),
and the next product is \(1-4u\) in the \(S\)-coordinate. Multiplying
by \(X\) gives \(Y=(1-4u)(v+w)=v+9w\). Each permutation gives the
same \(S\)-coordinate. Its exterior sign cancels its sign in \(f_s\).
Thus \(f_s\) evaluates to \(9!Y\otimes e_{9s+1}\cdots e_{9s+9}\).
Now \(Y^2=1-9u\); multiplying this on the right by \(Y\) gives
\(v+27w\), while \(Y(1-9u)=v\). Hence the value of the associator is
\[
 (f_0,f_1,f_2)\ \longmapsto\
       27(9!)^3w\otimes e_1\cdots e_{27}\ne0 .
\]
The exterior monomial belongs to the usual exterior basis and its
coefficient is nonzero in \(k\). The universal property of \(A\) gives
the required internal nonassociativity, with or without a free unit.
\end{proof}

\begin{corollary}\label{cor:filippov-finite-dim}
If \(d\ge1\) and \(n=2m+1>d\) with \(m\ge1\), the common identity ideal of
all alternative \(k\)-algebras of dimension at most \(d\) in a free
alternative algebra of rank at least \(3n\) is nonassociative. In
particular the same holds for the identity ideal of each such algebra.
\end{corollary}
\begin{proof}
Alternate the word obtained by multiplying \(m\) successive pairs in a
fixed bracketing and then multiplying the result on the right by the last
variable. By its degree and alternation this is an identity of each
algebra in the stated class. Use \(3n\) exterior generators and three
disjoint blocks. At \(X=v+w\), each pair is \(1-u\); since
\((1-iu)(1-ju)=1-(i+j)u\), the product of the pairs is \(1-mu\).
The last multiplication gives \(Y_n=v+nw\). As \(Y_n^2=1-nu\),
\((Y_n^2)Y_n=v+3nw\) and \(Y_n(Y_n^2)=v\). The evaluated associator
is \(3n(n!)^3w\otimes e_1\cdots e_{3n}\ne0\).
\end{proof}

\section[Infima of maximal ring topologies (D3.2)]{Infima of maximal ring topologies}
\label{sec:infima}

Order topologies by inclusion. A maximal ring topology is a nondiscrete ring topology whose only strictly finer ring topology is the discrete one. Arnautov asked in 1993 whether every ring topology on a ring, or even on a division ring, is the infimum of a family of maximal ring topologies in the lattice of all topologies. The distinction between an infimum there and an infimum among compatible topologies matters even for two field topologies \cite{ShellInf}. On a countable field, many maximal field topologies refine each nondiscrete metrizable field topology \cite[Theorem~3.1]{AEFields}. The following obstruction concerns their common lower bounds.

\begin{theorem}\label{thm:top-inf}
There is a countable perfect field with a nondiscrete Hausdorff field topology \(\tau\) and a strictly finer field topology contained in every maximal ring topology above \(\tau\). In particular, \(\tau\) is not an infimum of maximal ring topologies, either among all topologies or among ring topologies. It is also not an infimum of maximal field topologies in the field-topology lattice.
\end{theorem}

\begin{proof}
Fix a prime \(p\) and algebraically independent \(t_1,t_2,\ldots\) over \(\mathbb F_p\). In an algebraic closure put
\[
 K=\bigcup_{n\ge0}\mathbb F_p(t_i^{1/p^n}:i\ge1),\qquad
 A=\mathbb F_p[t_i,t_i^{\,1+1/p^n}: i,n\ge1].
\]
Each rational function uses finitely many generators, so \(K\) is countable. By taking \(p\)-th roots of its numerator and denominator at the next stage, every element of \(K\) has a \(p\)-th root in \(K\). The quotient \(t_i^{1+1/p^n}/t_i\) shows that \(K\) is the fraction field of \(A\). Evaluation at the origin is a surjection \(A\to\mathbb F_p\); localize \(A\) at its kernel \(\mathfrak m\) and write \(R=A_{\mathfrak m}\).

Fix \(j\). At stage \(n\) take the order of vanishing at \(t_j^{1/p^n}=0\), treating the other variables as coefficients, and divide by \(p^n\). The resulting order \(v_j\) is independent of the stage: replacing a variable by its \(p\)-th power multiplies its order by \(p\). In a nonzero numerator from \(A\), every positive exponent of \(t_j\) is at least \(1\). Collecting like monomials can remove an exponent, but cannot produce one strictly between \(0\) and \(1\). A denominator from \(A\setminus\mathfrak m\) has a nonzero full constant term; its coefficient of \(t_j^0\) is therefore nonzero. Thus
\[
 v_j(r)\in\{0\}\cup[1,\infty)\quad(0\ne r\in R),\qquad
 v_j(r^p)\in\{0\}\cup[p,\infty).
\]

Use the additive subgroups \(aR\), for \(a\in K^\times\), as basic neighborhoods of zero, and translate them at every point. If \(b/a=u/v\) with \(u,v\in R\setminus\{0\}\), then \(auR=bvR\subseteq aR\cap bR\). This defines an additive group topology \(\tau\). Every basic neighborhood is nonzero. For \(x\ne0\), \(x\notin xt_1R\) because \(v_1(t_1^{-1})=-1\). Hence \(\tau\) is nondiscrete and Hausdorff. Multiplication by any nonzero scalar permutes the basic subgroups. Given \(aR\), take \(cR\subseteq R\cap aR\); then \((cR)(cR)\subseteq cR\). This gives continuity of multiplication at zero, and the expansion \((x+h)(y+k)-xy=xk+yh+hk\), with the three terms in \(aR\) for \(h,k\) sufficiently small, gives it everywhere. For inversion at \(1\) choose \(dR\subseteq aR\cap t_1R\). If \(h\in dR\), then \(h\in\mathfrak mR\), \(1+h\) is a unit of the local ring \(R\), and
\[
 (1+h)^{-1}-1=-h(1+h)^{-1}\in dR.
\]
Scalar multiplication transports this calculation to any point of \(K^\times\). Thus \(\tau\) is a field topology.

Write \(F(x)=x^p\) and \(R^p=F(R)\). If \(aR\subseteq R^p\) for \(a\ne0\), choose \(j\) outside the finite set of variables occurring in \(a\). Then \(at_j\in aR\) has \(v_j(at_j)=1\), impossible for an element of \(R^p\). In particular, \(F(R)\) is not \(\tau\)-open, although \(R\) is.

For any ring topology \(\sigma\) on \(K\), transport it by the field automorphism \(F\), writing \(F_*\sigma=\{F(U):U\in\sigma\}\). As \(F\) is a polynomial, \(F^{-1}(U)\in\sigma\) for \(U\in\sigma\); hence \(\sigma\subseteq F_*\sigma\). Transport preserves ring topologies, field topologies and nondiscreteness. It follows that \(F_*\sigma=\sigma\) whenever \(\sigma\) is maximal among nondiscrete ring topologies, or among nondiscrete field topologies. But \(F_*\tau\supsetneq\tau\), since it contains the open set \(F(R)\). If a maximal topology \(\sigma\) of either kind contains \(\tau\), then \(F_*\tau\subseteq F_*\sigma=\sigma\). This strictly finer common lower bound proves the assertions.
\end{proof}

\section[Extension to monoid rings (D3.6)]{Extension to monoid rings}
\label{sec:monoidtop}

Let \(R[G]\) be the ordinary monoid ring of a unital associative ring \(R\) and a monoid \(G\) with identity \(e\): its additive group is the direct sum of copies \(R[g]\), and \((r[g])(s[h])=rs[gh]\). The inclusions are \(r\mapsto r[e]\) and \(g\mapsto 1[g]=[g]\). Arnautov and Mikhalev proved extension theorems for discrete monoids when the coefficient ring is commutative unital or Hausdorff locally left-bounded unital \cite[Theorems 2.2 and 2.4]{AMDiscrete89}. Their 1992 article discusses extending the two topologies simultaneously \cite{AMExt92}. The 1993 question asks whether the given coefficient topology extends to the monoid ring of a discrete monoid. In the separated convention used by Arnautov \cite[p.~747]{Arnautov70}, the answer is negative. Independently of separation, an extension inducing the discrete topology on the monoid can also fail. Yunusova's later sufficient conditions concern extending a specified pseudonorm and a metric for a free monoid \cite{Yunusova18}.

\begin{theorem}\label{thm:monoidtop}
There are a countable metrizable Hausdorff unital ring \(R\) and a four-generated discrete monoid \(G\) with absorbing element \(z\ne e\) such that every ring topology on \(R[G]\) making the coefficient inclusion continuous satisfies
\[
 [e]-[z]\in\overline{\{0\}}.
\]
Consequently there is no Hausdorff ring-topology extension to \(R[G]\), and no ring-topology extension inducing the discrete topology on \(G\).
\end{theorem}

\begin{proof}
Use the unital embeddings \(M_{2^k}(\mathbb Q)\to M_{2^{k+1}}(\mathbb Q)\), \(X\mapsto X\otimes I_2\), \(k\ge0\), and let \(R\) be their increasing union. It is countable. For a representative \(X\in M_n(\mathbb Q)\) write \(N(X)\) for the Euclidean operator norm on \(\mathbb R^n\) and \(r(X)=\operatorname{rank}(X)/n\). Tensoring with an identity matrix of size \(m\) gives an orthogonal direct sum of \(m\) copies of the operator, so neither quantity depends on the stage. On the union define
\[
 p(X)=\inf_{A+B=X}\{N(A)+r(B)\},\qquad A,B\in R.
\]
Both \(N\) and \(r\) are subadditive: for rank this follows from \(\operatorname{im}(B+D)\subseteq\operatorname{im} B+\operatorname{im} D\) at a common stage. Adding two decompositions and taking infima gives subadditivity of \(p\); also \(p(0)=0\) and \(p(-X)=p(X)\).

To check separation across all stages, represent \(0\ne X\) in size \(n\) and choose a real unit vector \(v\) with \(\|Xv\|=N(X)\). For a decomposition \(X\otimes I_m=A+B\) at a common stage, either \(\operatorname{rank}B\ge m\), giving \(r(B)\ge1/n\), or the \(m\)-dimensional space \(v\otimes\mathbb R^m\) meets \(\ker B\) nontrivially. On \(v\otimes\mathbb R^m\) the operator \(X\otimes I_m\) multiplies lengths by \(N(X)\); testing \(A\) at a unit vector in the intersection gives \(N(A)\ge N(X)\). Thus \(p(X)\ge\min\{N(X),1/n\}>0\), and \(d(X,Y)=p(X-Y)\) is a metric.

For \(X=A+B,\ Y=C+D\), we have \(XY=AC+(AD+BY)\). Since \(N(AC)\le N(A)N(C)\) and \(r(AD+BY)\le r(D)+r(B)\), conditions \(p(X),p(Y)<\delta\) give \(p(XY)<\delta^2+2\delta\), by choosing decompositions of cost \(<\delta\). For fixed \(T\),
\[
 p(TX),p(XT)\le\max\{1,N(T)\}\,p(X),
\]
by multiplying the two terms of a decomposition separately. Expanding \((T+X)(S+Y)-TS=TY+XS+XY\) proves joint continuity at all pairs. This makes \(R\) a topological ring. For the matrix unit \(E_{ij}\) in size \(n\), the decompositions into a pure norm term or a pure rank term give
\[
 p(tE_{ij})\le\min\{|t|,1/n\},\qquad p(tI)\le |t| \quad(t\in\mathbb Q).
\]

Now let \(G\) be the monoid of partial bijections generated on the set of finite binary words by prefixing \(0\) or \(1\) and by the two corresponding partial inverses. Composition is read from right to left. Its identity \(e\) fixes every word; its zero \(z\) is the empty map, obtained by prefixing \(1\) and then deleting an initial \(0\). Give \(G\) the discrete topology. Let \(v_i\) prefix \(0^i1\), and let \(u_i\) delete that prefix, for \(i\ge1\). These operations belong to \(G\). Since the prefixes are pairwise incomparable, \(u_iv_j=e\) if \(i=j\) and \(u_iv_j=z\) otherwise. In \(R[G]\) put \(H=[e]-[z]\). Its two coefficients show that \(H\ne0\); absorption in \(G\) gives \([z]H=0\) and \([e]H=H\).

Let any ring topology on \(R[G]\) make the coefficient inclusion continuous, and take a neighborhood \(O\) of zero. Continuity of \((X,Y,Z)\mapsto XYZH\) gives zero neighborhoods \(V_1,V_2,V_3\) with \(V_1V_2V_3H\subseteq O\). There is an \(\epsilon>0\) such that \(p(y)<\epsilon\) implies \(y[e]\in V_2\). Choose a power of two \(n>1/\epsilon\); for the matrix units at this stage,
\[
 Y_t=t^{-2}E_{11}[e]\in V_2\qquad(0\ne t\in\mathbb Q)
\]
by the rank bound. For this fixed \(n\) put
\[
 X_t=\sum_{i=1}^n tE_{i1}[u_i],
 \qquad Z_t=\sum_{j=1}^n tE_{1j}[v_j].
\]
Both are \(tI[e]\) times a fixed element of \(R[G]\), so both tend to zero as \(t\to0\) through nonzero rationals. Choose \(t\) with \(X_t\in V_1,\ Z_t\in V_3\). Matrix multiplication gives \(E_{i1}E_{11}E_{1j}=E_{ij}\); therefore
\[
 X_tY_tZ_tH
 =\sum_{i,j} E_{ij}[u_iv_j]H
 =\sum_i E_{ii}H=H.
\]
Thus \(H\in O\). In an additive topological group membership in every neighborhood of zero is equivalent to membership in \(\overline{\{0\}}\): translate a neighborhood of the point to zero and use negation. It follows that \([e]\) and \([z]\) are topologically indistinguishable, proving both conclusions.
\end{proof}

The separation or simultaneous-extension requirement distinguishes the question from extending the coefficient topology alone in an arbitrary non-Hausdorff space. In the latter setting the augmentation \(\sum_g r_g[g]\mapsto\sum_g r_g\) is a ring homomorphism restricting to the identity on \(R\). Inverse images of open sets under this map give a ring topology inducing the given topology on \(R\) and the indiscrete topology on \(G\).

\section[Continuous inversion after coarsening (D3.8)]{Continuous inversion after coarsening}
\label{sec:inversion}

A ring topology on a division ring need only make addition, additive inversion and multiplication continuous. A nonindiscrete ring topology on a division ring is Hausdorff: the closure of zero is a two-sided ideal, and if it is the whole division ring the topology is indiscrete. A division-ring topology also makes \(x\mapsto x^{-1}\) continuous on the nonzero elements with their subspace topology. On a commutative field every Hausdorff ring topology contains a Hausdorff field topology \cite{GKO51,Mutylin69,ShellInf}. In 1993 Arnautov communicated the question for division rings; Shakhmatov recorded it as open in 2004 \cite[p.~368]{Shakh04}. Existence of some nondiscrete division-ring topology, as in \cite{AESkew21}, imposes no comparison with the topology initially given.

\begin{theorem}\label{thm:top-inversion}
A countable noncommutative division ring of characteristic zero admits a first-countable nondiscrete Hausdorff ring topology \(\tau\) such that inversion is discontinuous at \(1\) for every Hausdorff ring topology contained in \(\tau\).
\end{theorem}

\begin{proof}
We first construct an extension of a countable division ring \(F\). With \(x\) commuting with \(F\), form
\[
 L=\bigcup_{r\ge0} F((x^{1/3^r})).
\]
At stage \(r\) a series has exponents in \(3^{-r}\mathbb Z\) bounded below. The inclusion into stage \(r+1\) preserves all exponents and coefficients. Convolution has only finitely many terms at each exponent. A nonzero series factors as a unit monomial times \(1+h\), with \(h\) of positive order (or zero). Each coefficient of \(\sum_{k\ge0}(-h)^k\) is a finite sum; the finite geometric sum identity gives an inverse of \(1+h\) on both sides. Thus \(L\) is a division ring. The substitution \(\sigma(x^q)=x^{3q}\), fixing coefficients and applied termwise, is an automorphism: its inverse divides all exponents by three.

Form \(T=L((t;\sigma))\) of series of integral \(t\)-degree bounded below, with coefficients on the left and product
\[
 (a t^i)(b t^j)=a\,\sigma^i(b)t^{i+j}.
\]
Products and triple products have finite coefficient sums in each degree. Both associations of three monomials give coefficient \(a\sigma^i(b)\sigma^{i+j}(c)\); this proves associativity. A nonzero monomial \(a t^i\) has inverse \(\sigma^{-i}(a^{-1})t^{-i}\). Factoring out the leading monomial on the left and applying the same two-sided geometric series to the positive \(t\)-degree remainder gives an inverse for every nonzero element of \(T\).

In \(T\) set \(s=t,\ b=xt,\ v=x^2t\). They commute with \(F\), and \(v=bs^{-1}b\). The ordinary words in \(s,b,v\), including the empty word, are linearly independent over \(F\). Write each letter as \(x^{d_j}t\), \(d_j\in\{0,1,2\}\). Since \(t^i x^d=x^{3^i d}t^i\) for \(i\ge0\), the word of length \(\ell\) evaluates to
\[
 x^{d_1+3d_2+\cdots+3^{\ell-1}d_\ell}t^\ell.
\]
The \(t\)-degree recovers the length; successive remainders and divisions by \(3\) recover the digits at that length. Extracting first the \(t\)-coefficient and then the \(x\)-coefficient separates the words in every finite \(F\)-linear combination. Consequently the ordinary subring \(B\) generated by \(F,s,b,v\) admits a homomorphism \(\pi:B\to F\) obtained by fixing \(F\) and substituting \((s,b,v)=(1,0,1)\): the unique expansions multiply by concatenation, and the substituted values commute with all coefficients. Its kernel \(P\) satisfies
\[
 P\cap F=0,\qquad s-1,\ b,\ v-1\in P.
\]
The division subring generated by \(F,s,b\) contains \(v\). It is countable since its elements are values of finite expressions in a countable alphabet using the ring operations and inverses of nonzero elements.

Starting from \(D_0=\mathbb Q\), repeat the construction with \(F=D_{n-1}\), fresh variables and generated division subring \(D_n\). Denote the corresponding letters, subring and kernel by \(s_n,b_n,v_n,B_n,P_n\), respectively. Identifying each \(D_{n-1}\) with the constant subring of the new stage gives a countable division ring \(D=\bigcup_{n\ge0}D_n\) of characteristic zero. It is noncommutative: the words \(s_1b_1\) and \(b_1s_1\) are distinct terms of the independent family.

Use the additive subgroups \(U_N=\sum_{n\ge N}P_n\), \(N\ge1\), as a neighborhood base at zero, the sums being finite. These groups decrease. For \(j<k\), \(P_j\subseteq D_{k-1}\subseteq B_k\) and \(P_k\) is an ideal of \(B_k\); hence \(P_jP_k,P_kP_j\subseteq P_k\). Also \(P_k^2\subseteq P_k\), so \(U_NU_N\subseteq U_N\). For \(a,b\in D\), take \(M\ge N\) large enough that \(a,b\in D_{M-1}\). For each \(k\ge M\), left or right multiplication by \(a\) or \(b\) preserves \(P_k\). It follows that \(aw+ub+uw\in U_N\) whenever \(u,w\in U_M\). This proves joint continuity of multiplication for the additive group topology.

We have \(U_N\cap D_{N-1}=0\). Indeed, if a finite sum \(\sum_{k\ge N}p_k\) with \(p_k\in P_k\) were in \(D_{N-1}\) and \(r\) were the greatest index with \(p_r\ne0\), subtracting the other summands would give \(p_r\in D_{r-1}\cap P_r=0\). Since every element belongs to some \(D_n\), the intersection of all \(U_N\) is zero, giving Hausdorffness. Each \(U_N\) contains the nonzero element \(b_N\), so the topology is nondiscrete.

Finally \(s_n\to1,\ b_n\to0,\ v_n\to1\), since \(s_n-1,b_n,v_n-1\in P_n\). These limits persist in every coarser topology. If a coarser Hausdorff ring topology had inversion continuous at \(1\), the nonzero elements \(s_n\) would satisfy \(s_n^{-1}\to1\). Multiplication would give \(v_n=b_ns_n^{-1}b_n\to0\), in contradiction with \(v_n\to1\).
\end{proof}

\section[The Jacobson radical of a differential polynomial ring (D3.58)]{The Jacobson radical of a differential polynomial ring}
\label{sec:ore58}
A two-sided ideal is \emph{nil} if each of its elements is nilpotent.
For an associative algebra $S$ and a derivation $d$, the differential
polynomial algebra $S[y;d]$ consists of finite sums $\sum s_jy^j$,
with multiplication determined by $ys=sy+d(s)$.
If $S$ has no identity, this is the ideal of polynomials with coefficients
in $S$ in the differential polynomial algebra of its unitization, where
$d$ kills the scalars. Write $J(S)$ for the Jacobson radical; an algebra
is semiprimitive if its Jacobson radical is zero.

\begin{theorem}\label{thm:ore58}
There is a unital associative $\mathbb Q$-algebra $R$ without nonzero
nil ideals and a derivation $d$ for which $J(R[y;d])\ne0$.
\end{theorem}

Amitsur proved that $J(R[y])=I[y]$ for a nil ideal $I$ of $R$
\cite{Ore58Amitsur}. Montgomery asked whether semiprimitivity still follows
from the absence of nonzero nil ideals in the presence of a derivation
(1993, \cite[p.~53]{dn}). For unital PI algebras in characteristic zero the answer is
affirmative \cite{Ore58BMP,Ore58BMS}. Smoktunowicz constructed a nonnil
algebra with Jacobson radical differential polynomial algebra over
subfields of the algebraic closure of a finite field
\cite[Theorem~1]{Ore58Smok}. Her Question~1 is Montgomery's question;
Question~3 asks, in particular, for such a nonnil algebra in characteristic
zero. In the 2015 preprint, Question~2 asks whether Amitsur's formula
holds in characteristic zero \cite{Ore58SmokPreprint}. We use her method of translations and relations on separated
blocks of words. Over $\mathbb Q$ the fixed space in a translation
span has the uniform bound in Lemma~\ref{lem:ore58bound} below.

\subsection*{Matrices for quasi-inverses}
Let $F=\mathbb Q$, and let $T=F\langle a,b,x\rangle$ have an identity.
Give $a,b$ degree one and $x$ degree zero. Set $A=aT+bT$ and
$K=TaT+TbT$. The words in $A$ start with $a$ or $b$ and split uniquely
into letters $ax^j,bx^j$ with $j\ge0$. Write $A_n$ for their span in
degree $n>0$. Thus $A_n=(A_1)^{\otimes n}$, with tensor product identified
with concatenation. The words in $K$ contain at least one $a$ or $b$.

On $T$ let $\partial x=1$ and $\partial a=\partial b=0$, extended by
Leibniz's rule. Each application of $\partial$ deletes one occurrence of
$x$, so $\partial$ is locally nilpotent. The automorphism $\gamma_s$
fixing $a,b$ and sending $x$ to $x+s$ equals $\exp(s\partial)$,
as follows on the generators and then by multiplicativity.

Enumerate the elements of $A$ as $r_1,r_2,\ldots$; this is possible
because $F$ and the set of words are countable. For each $r_i$ we
construct a square matrix $X_i$ of size $s_i$ with entries in $A_1$.
Write $r_i$ as a sum of scalar multiples of distinct words in the above
letters. Make each word of length $e$ into a directed cycle of length
$e$ based at a common vertex $0$, using $e-1$ vertices exclusive to that
word. Label its edges in order by its letters, multiplying the first
label by the scalar. Let $X_i$ be the adjacency matrix with each entry
the sum of the corresponding edge labels. For the zero polynomial take
a single vertex and the zero matrix. A walk from $0$ to $0$ splits
uniquely at its visits to $0$ into whole cycles. Thus $(X_i^n)_{00}$
is the component of degree $n$ of $\sum_{k\ge0}r_i^k$.

We choose positive integers $m_i$ below. Let $I$ be the two-sided ideal
of $T$ generated by all entries of $\gamma_s(X_i^{60m_i})$ for
$i\ge1$, $s\in F$. It is homogeneous, contained in $K$, and stable
under every $\gamma_s$. It is also $\partial$-stable: the coefficients
of the polynomial $\gamma_s(v)$ are linear combinations of its values
at distinct rational $s$, and its linear coefficient is $\partial v$.

In $T/I$ all entries of $X_i^n$ vanish for $n\ge60m_i$. Hence
$\sum_{0\le n<60m_i}(X_i^n)_{00}$ is a two-sided inverse of $1-r_i$
in $T/I$: in each degree the two inverse identities are those for the
geometric series, and the entries above the cutoff vanish. This uses
only finite coefficient calculations in each degree. For $u$ in the
image of $A$ and $v\in T/I$, the product $uv$ is again in the image of
$A$, a right ideal. Thus $1-uv$ is invertible for every $v$.
Consequently $u$ belongs to every maximal right ideal $M$: otherwise
$M+u(T/I)=T/I$, so $1-uv\in M$ for some $v$, whereas a proper
right ideal contains no units. Thus $u\in J(T/I)$. Since $a,b\in A$,
it follows that $K/I\subseteq J(T/I)$. For $z\in K/I$, its quasi-inverse
$(1-z)^{-1}-1=(1-z)^{-1}z$ belongs to $K/I$; hence $K/I$ is itself
a Jacobson radical algebra.

\subsection*{Separating a nonnil element from the relations}
Let $C_0=F$, and let $C_n\subseteq A_{2n}$ for $n>0$ be the span of
products of $n$ paired letters of the two forms $ax^jax^k,bx^jbx^k$,
$j,k\ge0$. Then $C_n=C_1^{\otimes n}$. Let $\pi_n:A_{2n}\to C_n$
delete basis words with unlike letters in any aligned pair (the
$x$'s are ignored when determining pairs). The projection commutes with
translations and is multiplicative across cuts at even degrees. Define
the $s_i\times s_i$ matrix $Y_i$ by applying $\pi_1$ entrywise to $X_i^2$.
For any choice of $m_i$, set
\[
 V_i=\operatorname{span}_F\{\gamma_s((Y_i^{m_i})_{uv}):
                   s\in F,\ u,v\text{ vertices of }X_i\}\subset C_{m_i}.
\]
With $L_i=20m_i$, put
\[
 E_i(n)=\sum_{1\le j\le n/L_i}
 C_{j L_i-2m_i}\,V_i\,C_{n-jL_i+m_i}\ \subseteq C_n .
\]
The sum is zero for $n<L_i$. Each summand imposes one restriction,
in the penultimate block of length $m_i$ of the $j$th successive
block of length $L_i$.

\begin{lemma}\label{lem:ore58window}
For every $n>0$, one has $\pi_n(I\cap A_{2n})\subseteq\sum_i E_i(n)$.
\end{lemma}
\begin{proof}
Expand a homogeneous element of $I$ in terms
$h\gamma_s((X_i^{60m_i})_{uv})k$ with monomial $h,k$, including $1$.
Project onto words starting with $a$ or $b$; a term with $h$ starting
with $x$ projects to zero, and the other terms remain unchanged.
Thus for an element of $I\cap A_{2n}$ only the latter terms matter.
Write $m=m_i$ and $d=\deg h$. Choose the first integer
$p=2(20jm-2m)\ge d$, $j\ge1$. The initial value is $36m$ and successive
values differ by $40m$, so $0\le p-d<40m$. Split the matrix product
inside the relation after $p-d$ factors, and again $2m$ factors later.
After summing over the two cut indices, each term has a prefix of
degree $p$, a middle of degree $2m$, and a suffix of even degree
$2n-p-2m$ containing at least $2m$ factors of the relation. The cuts
are even in the entire word; each nonempty portion starts with $a$ or $b$,
and any initial $x$'s of $k$ only increase an exponent in the suffix.
The projected middle is an entry of $\gamma_s(Y_i^m)$ by multiplicativity
across pairs. The projected term therefore belongs to
$C_{20jm-2m}V_i C_{n-20jm+m}$, with $20jm\le n$ since the suffix
has at least $m$ pairs. This gives the inclusion.
\end{proof}

\begin{lemma}\label{lem:ore58bound}
Let $D$ be a locally nilpotent linear endomorphism of an $F$-space
and $v_1,\ldots,v_h$ vectors. In the span $V$ of their
$\exp(sD)$-translates, $\dim(V\cap\ker D)\le h$.
\end{lemma}
\begin{proof}
Each translate is a polynomial in $s$ with coefficients $D^kv_j/k!$.
Interpolation shows that $V$ is exactly the span of all $D^kv_j$.
It is finite dimensional and $V/DV$ is spanned by the $h$ classes of
the $v_j$. Rank-nullity on $V$ proves the bound.
\end{proof}

Set $L_0=1$ and successively $m_i=(s_i^2+2)L_{i-1}$,
$L_i=20m_i$. We construct equivariant surjections
$P_i:C_{L_i}\to H_i$ such that, on every $C_{kL_i}$, their blockwise
tensor powers kill $E_j(kL_i)$ for $1\le j\le i$. Here equivariance
is with respect to $\partial$, acting on a tensor product by the sum of its
actions on the factors. The coefficients of the polynomial
\[
 u_i(t)=P_i\big((a^2+t b^2)^{L_i}\big)\in H_i[t]
\]
will span at least two dimensions. For $i=0$ use the identity on $C_1$;
the coefficients are $a^2,b^2$.

Given $P_{i-1}$, put $q=m_i/L_{i-1}$ and $H=H_{i-1}^{\otimes q}$.
Blockwise application of $P_{i-1}$ gives a map $P:C_{m_i}\to H$.
The subspace $V'=P(V_i)$ is the translation span of at most $s_i^2$
vectors, the images of the entries of $Y_i^{m_i}$. Equivariance and
Lemma~\ref{lem:ore58bound} give $\dim(V'\cap\ker\partial)\le s_i^2$.
On each block of length $L_i$, first apply $P$ on its twenty successive
$m_i$-blocks, then quotient the nineteenth copy of $H$ by $V'$:
\[
 P_i:C_{L_i}\longrightarrow
 H_i=H^{\otimes18}\otimes (H/V')\otimes H .
\]
This is surjective and equivariant, since $V'$ is $\partial$-stable.
Tensor powers of its first step kill every old restriction by induction:
each old period divides $L_{i-1}$, so a restricted slot lies wholly
in one of the $L_{i-1}$-blocks. A new restriction in $E_i(kL_i)$ lies
in the nineteenth $m_i$-block of one of the $k$ blocks and is annihilated
by the quotient there.

Write $w=u_{i-1}$ and $v(t)=w(t)^{\otimes q}\in H[t]$. All coefficients
are invariant since the original $a^2,b^2$ are fixed. Two linear
functionals on $H_{i-1}$ have values $f(t),g(t)$ on $w(t)$ that are
linearly independent: restriction of functionals to its coefficient
space has rank at least two. The corresponding tensor functionals on
$v(t)$ give $f(t)^{q-j}g(t)^j$ for $0\le j\le q$. These polynomials
are linearly independent: the nonconstant rational function $g/f$
takes infinitely many values on $F$ away from the poles (each prescribed
value has only finitely many preimages). It satisfies no nonzero
polynomial over $F$. The coefficient span of $v$ thus has dimension
at least $q+1$. In $H/V'$ its dimension is at least $q+1-s_i^2\ge2$,
by the estimate on the invariant part of $V'$.
Over the infinite field $F$, the values of a vector polynomial span
its coefficient space by interpolation. We may therefore choose
$r,s\in F$ with the two values $[v(r)],[v(s)]$ independent in $H/V'$.
Now
\[
 u_i(t)=v(t)^{\otimes18}\otimes[v(t)]\otimes v(t).
\]
At $r,s$ the exterior tensor factors are nonzero and the middle
factors are independent. Applying a functional to the middle factor
that vanishes on just one of these two vectors shows that the two values
of $u_i$ are independent. This completes the induction.

Suppose $(a+b^2)^h\in I$ for some $h\ge1$. For $n\ge h$ and
$0\le k\le n$, take the degree-$2n$ part of $(a+b^2)^{2n-k}$.
It lies in $I$ by homogeneity and consists of the words with exactly
$k$ factors $b^2$ and $2n-2k$ factors $a$. After $\pi_n$ it is
the coefficient of $t^k$ in $(a^2+t b^2)^n$: the surviving words
consist entirely of pairs $aa,bb$, with each run of $b$'s tiled uniquely
by $b^2$ and each run of $a$'s uniquely by single $a$'s in the original
expansion. Lemma~\ref{lem:ore58window} puts every coefficient in
$\sum_i E_i(n)$. Take $n=L_j\ge h$. Terms with $i>j$ vanish, and
$P_j$ kills the others, contradicting the two independent coefficients
of $u_j$. Thus $a+b^2$ is not nilpotent in $K/I$.

\subsection*{The coefficient ring}
If a subspace $M\subset T$ is stable under $\partial$ and right
multiplication by $x$, then
\[
 M=\bigoplus_{j\ge0}(M\cap\ker\partial)x^j .
\]
Indeed for $v\ne0$ take the largest $j$ such that $\partial^jv\ne0$.
Subtracting $(\partial^j v)x^j/j!$ eliminates its $j$th derivative.
Induction gives the expansion; applying the highest occurring
derivative to a relation proves uniqueness. Apply this to $K$ and
$I$. With $P=K\cap\ker\partial$, $D(p)=xp-px$ preserves both $P$ and
$P\cap I$, since $[\partial x,p]=[1,p]=0$.
Consequently $Z=P/(P\cap I)$ carries the induced derivation $D$ and
\[
 Z[y;D]\longrightarrow K/I,\qquad
 \sum_j (p_j+P\cap I)y^j\longmapsto \sum_j p_jx^j+I
\]
is an isomorphism: the two direct sums give bijectivity, and the
relation $xp=px+D(p)$ gives multiplicativity. We have proved:

\begin{corollary}\label{cor:ore58charzero}
There is a nonnil $\mathbb Q$-algebra $Z$ such that $Z[y;D]$ is
Jacobson radical. In particular the characteristic-zero alternative
of \cite[Question~3]{Ore58Smok} holds.
\end{corollary}
\begin{proof}
The element $a+b^2$ is killed by $\partial$, so its nonnilpotent image
belongs to $Z$. The entire algebra $K/I$ was shown above to be radical.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ore58}]
Let $N$ be the sum of all nil two-sided ideals of $Z$. A sum of two nil
ideals is nil: an element of the sum is nilpotent modulo the first ideal,
so some power lies there and a further power is zero. Finite sums satisfy
the same assertion by induction, and every element of $N$ belongs to a
finite sum. Moreover $N$ is an $F$-space: any nonzero rational multiple
of a nil ring ideal is again a nil ring ideal. For $b\in N$ with $b^e=0$,
expand $D^e(b^e)=0$ by Leibniz's rule. Each term with an undifferentiated
factor belongs to $N$; the remaining term, with each factor differentiated
once, is $e!(Db)^e$. Hence $(Db)^e\in N$. The additive group $N+D(N)$
is a two-sided ideal: $zDb=D(zb)-(Dz)b$ and $(Db)z=D(bz)-bDz$.
An element $b_0+Db$ of this ideal has a power in $N$, hence is nilpotent.
By maximality of $N$, $D(N)\subseteq N$.

The algebra $B=Z/N$ is nonzero because $Z$ is not nil. A nil ideal of
$B$ would lift to a nil ideal of $Z$, by the same power argument, so
$B$ has no nonzero nil ideal. For the induced derivation $d$, the
coefficient quotient $Z[y;D]\to B[y;d]$ is onto. Quasi-inverses pass to
quotients, so the nonzero ring $B[y;d]$ is Jacobson radical.
Take $R=F\oplus B$ with the usual unitization multiplication and extend
$d$ by zero on $F$. Every nil ideal of $R$ projects to zero in $F$,
hence is a nil ideal of $B$ and vanishes. For $c\in B[y;d]$ and
$v\in R[y;d]$, the element $cv$ lies in the radical ideal $B[y;d]$ and
has a quasi-inverse there. Thus $1-cv$ is invertible in $R[y;d]$.
It follows that $0\ne B[y;d]\subseteq J(R[y;d])$, as required.
\end{proof}

\begin{corollary}
There is a unital associative algebra $R$ of characteristic zero
with a derivation $d$ for which $J(R[y;d])$ is not $I[y;d]$ for
any nil ideal $I$ of $R$. Thus Question~2 of
\cite{Ore58SmokPreprint} has a negative answer.
\end{corollary}
\begin{proof}
For the algebra in Theorem~\ref{thm:ore58}, the only nil ideal is
zero, but the Jacobson radical of its differential polynomial ring is nonzero.
\end{proof}

\section[Essential identities with Hopf operators (D3.97)]{Essential identities with Hopf operators}
\label{sec:kharchenko-hopf}
Let \(H\) be a Hopf algebra over a field \(k\), with coproduct \(\Delta\)
and counit \(\varepsilon\). A unital associative left \(H\)-module algebra
is a unital associative algebra \(R\) with an \(H\)-action satisfying
\[
 g\cdot(rs)=\sum_{(g)}(g_{(1)}\cdot r)(g_{(2)}\cdot s),\qquad
 g\cdot1=\varepsilon(g)1 ,
 \quad \Delta(g)=\sum_{(g)}g_{(1)}\otimes g_{(2)}.
\]
A generalized multilinear identity with \(H\)-operators is a sum of
products of the operated variables \(h\cdot x_i\) with coefficients
from \(R\) interspersed, each variable occurring once in each product,
whose value is always zero. Group its terms by the order of the
variables. The identity is \emph{essential} if the two-sided ideal of
\(R\) generated by the values of these groups contains \(1\).
Kharchenko asked in 1993 whether such an algebra must satisfy a
nonzero ordinary polynomial identity over \(k\). For automorphism identities the conclusion
holds by Kharchenko's theorem \cite[Theorem~17]{seat4Kharchenko}.
C\'ardenas Montoya and Riley obtain PI conclusions for normalized
operator identities under finite-dimensional action hypotheses
\cite{seat4CR}.

\begin{theorem}\label{thm:kharchenko-hopf}
Over every field \(k\) there is a Hopf algebra \(H\) acting on a free
unital associative \(k\)-algebra \(R\) with no ordinary polynomial
identity, such that \(R\) satisfies an essential identity of degree two
with \(H\)-operators. More precisely, an element \(h\in H\) acts as
projection onto the scalars along the ideal of positive-degree words.
\end{theorem}

We construct the operator from rectangular matrices over a nonzero
algebra. The algebra below is a specialization of Bichon's
bilinear-form construction \cite[Definition~3.1 and Proposition~3.4]{seat4Bichon}.
We give the reductions explicitly, since their validity over arbitrary
fields is useful here.

\begin{lemma}\label{lem:rect-kharch}
Let \(K/k\) contain a root \(q\) of \(q^2+3q+1=0\).
There is a nonzero \(K\)-algebra \(C\) with a \(3\)-by-\(2\) matrix
\(X\) and a \(2\)-by-\(3\) matrix \(Y\) such that \(XY=I_3\),
\(YX=I_2\). Starting at either matrix one may repeatedly take the
transpose of its rectangular inverse.
\end{lemma}
\begin{proof}
Write \(\pi=(2\ 3)\) on \(\{1,2,3\}\) and \(e_{ij}=\delta_{\pi(i),j}\).
Use the unital algebra on \(a_1,a_2,a_3,b_1,b_2,b_3\) with the
following defining relations, written as reduction rules:
\begin{align}
 b_i a_j&\longmapsto q a_i b_j-q e_{ij}, \label{eq:rect-ba}\\
 a_3a_2&\longmapsto -Q,&a_3b_2&\longmapsto -q-P,&
 b_3b_2&\longmapsto -T,\label{eq:rect-tails}
\end{align}
where \(Q=a_1^2+a_2a_3,\ P=a_1b_1+a_2b_3,\ T=b_1^2+b_2b_3\).
We check that the empty word survives. Order the letters as listed
and use length followed by lexicographic order on words. Every
replacement strictly lowers the word in any context. There are no
inclusion ambiguities, since every left side has length two. The
possible overlaps correspond to a final letter of one left side
beginning another. These give just the following four families.

For \(b_i a_3a_2\), applying the leftmost rule and then reducing within
the resulting terms gives
\[
 q a_i(q a_3b_2-q e_{32})-q e_{i3}a_2
 =-q^2a_iP-(q^3+q^2)a_i-q e_{i3}a_2
\]
after using \(a_3b_2=-q-P\). Starting instead with \(-b_i Q\)
gives
\[
 -q^2a_iP+2q^2a_i+q(e_{i1}a_1+e_{i2}a_3)
\]
by reducing \(b_i a_1,b_i a_2\) and then \(b_1a_1,b_2a_3\).
The first result minus the second is \(-(q^3+3q^2+q)a_i=0\),
because \(e_{i1}a_1+e_{i2}a_3+e_{i3}a_2=a_i\).

For \(b_i a_3b_2\), reducing the left pair gives
\(q a_i b_3 b_2-q e_{i3}b_2\), hence \(-q a_iT-q e_{i3}b_2\).
Reducing the right pair gives
\(-q b_i-b_iP=-q b_i-q a_iT+q(e_{i1}b_1+e_{i2}b_3)\).
These agree by the same permutation identity with \(b\) in place of \(a\).

For \(a_3 b_2 a_j\), the left pair gives
\(-q a_j-Pa_j=-q a_j-q Qb_j+q(a_1e_{1j}+a_2e_{3j})\).
The right pair gives \(q a_3a_2b_j-q a_3e_{2j}=-q Qb_j-q a_3e_{2j}\).
They agree because \(a_1e_{1j}+a_2e_{3j}+a_3e_{2j}=a_j\).

For \(b_3 b_2 a_j\), the left reduction is \(-T a_j\).
Use \eqref{eq:rect-ba} first on \(b_1a_j,b_3a_j\) and then on
\(b_1a_1,b_2a_3\); this gives
\[
 -q^2 P b_j+2q^2 b_j+q(e_{1j}b_1+e_{3j}b_2).
\]
The right reduction gives \(q b_3a_2b_j-qe_{2j}b_3\). Using
\(b_3a_2=q a_3b_2-q\), then \(a_3b_2=-q-P\), gives
\[
 -q^2 P b_j-(q^3+q^2)b_j-qe_{2j}b_3 .
\]
The difference is \((q^3+3q^2+q)b_j=0\).

Each calculation compares expressions obtained by successive
replacements; any further reductions of the common expression can be
made identically. Induction in the word order now gives a unique
normal form: two possible first replacements either coincide, act on
disjoint pairs (then the two replacements commute by linearity), or
overlap as just computed, possibly inside a larger word. All succeeding
words are lower, where the induction hypothesis applies.
The normal-form map extended linearly kills every multiple, on both
sides by words, of every defining relation. Thus it kills their
two-sided ideal. It fixes the empty word, proving \(1\ne0\) in \(C\).

Set \(E=(e_{ij})\), \(F=\left(\begin{smallmatrix}0&1\\-q^{-1}&0
\end{smallmatrix}\right)\); note that \(q\ne0\) and \(E^{-1}=E=E^t\).
Let \(Y\) have rows \((a_i)_i,(b_i)_i\), and set \(X=E^{-1}Y^tF\).
The \(i\)-th row of \(X\) is \((-q^{-1} b_{\pi(i)},a_{\pi(i)})\).
Equation \eqref{eq:rect-ba} gives
\[
 (XY)_{ij}=-q^{-1}b_{\pi(i)}a_j+a_{\pi(i)}b_j
            =e_{\pi(i),j}=\delta_{ij}.
\]
Summing over \(i=1,2,3\), \eqref{eq:rect-tails} says
\(\sum a_i a_{\pi(i)}=\sum b_i b_{\pi(i)}=0\) and
\(\sum a_i b_{\pi(i)}=-q\). These equalities make the two off-diagonal
entries of \(YX\) zero and its first diagonal entry \(1\). The
other is
\(\sum b_i a_{\pi(i)}=q\sum a_i b_{\pi(i)}-3q=-q^2-3q=1\).
In Bichon's notation \(Y\) is the defining matrix of
\(\mathcal B(F,E)\).

Now \(Y^t=EXF^{-1}\) and \(X^t=F^tY(E^{-1})^t\).
For invertible scalar matrices \(P_0,Q_0\) of compatible sizes,
\((P_0 X Q_0)^{-1}=Q_0^{-1}YP_0^{-1}\). Transposing the latter
gives \((P_0^{-1})^tY^t(Q_0^{-1})^t\), since only the outer matrices
have to be commuted through entries of \(Y\), and their entries are
central. Thus the inverse-transpose takes a scalar modification of
\(X\) to another such modification; the displayed formula for \(X^t\)
gives the same assertion for \(Y\). This proves the last assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:kharchenko-hopf}]
Choose \(K\) by adjoining a root of \(q^2+3q+1\) to \(k\), and set
\(V=C\) regarded as a \(k\)-space. Let each entry of \(X,Y\) act on
\(V\) by left multiplication. Their matrix equalities persist, and
the scalar entries from \(K\) commute with these operators.

\smallskip\noindent\emph{The operators on \(V\).}
Partition five indices as \(L=\{1,2\},\ \{3\},\ D=\{4,5\}\).
Give a square matrix \(M_0\) the block \(X\) in rows \(L\cup\{3\}\)
and columns \(L\), and the block \(Y\) in rows \(D\) and columns
\(\{3\}\cup D\), with all other entries zero. Its inverse has \(Y\)
in rows \(L\) and columns \(L\cup\{3\}\), and \(X\) in rows
\(\{3\}\cup D\) and columns \(D\); the two products reduce to the
two rectangular inverse identities. Transposing this inverse restores
the original block positions. More generally, with rectangularly
invertible blocks \(U,W\) in those positions the inverse-transpose
replaces the blocks separately by \((U^{-1})^t,(W^{-1})^t\).
Lemma~\ref{lem:rect-kharch} therefore defines invertible matrices
\(M_{r+1}=(M_r^{-1})^t\) for every \(r\ge0\).

\smallskip\noindent\emph{The acting Hopf algebra.}
We use the matrix-coalgebra instance of Takeuchi's free Hopf algebra
\cite{seat4Takeuchi}. Present \(H\) over \(k\) by the entries \(z^r_{ij}\)
of matrices \(Z_r\) (\(r\ge0,\ 1\le i,j\le5\)), with relations
\(Z_r Z_{r+1}^t=I_5=Z_{r+1}^t Z_r\).
Define on these entries
\[
 \Delta z^r_{ij}=\sum_l z^r_{il}\otimes z^r_{lj},\qquad
 \varepsilon(z^r_{ij})=\delta_{ij},\qquad S(z^r_{ij})=z^{r+1}_{ji},
\]
extending \(\Delta,\varepsilon\) multiplicatively and \(S\)
antimultiplicatively. The coproduct on the two relations reduces as
follows (all sums range over the five indices):
\begin{align*}
 \sum_{l,a,b} z^r_{ia} z^{r+1}_{jb}\otimes z^r_{al}z^{r+1}_{bl}
 &=\sum_a z^r_{ia}z^{r+1}_{ja}\otimes1=\delta_{ij}(1\otimes1),\\
 \sum_{l,a,b} z^{r+1}_{la}z^r_{lb}\otimes z^{r+1}_{ai}z^r_{bj}
 &=\sum_a 1\otimes z^{r+1}_{ai}z^r_{aj}=\delta_{ij}(1\otimes1).
\end{align*}
The counit respects the relations, so in particular \(H\ne0\).
Under \(S\) each sum in the first matrix relation becomes
\(\sum_l z^{r+2}_{lj}z^{r+1}_{li}=\delta_{ji}\); the second gives
\(\sum_l z^{r+1}_{jl}z^{r+2}_{il}=\delta_{ji}\). Coassociativity
follows since both triple-tensor coproducts of \(z^r_{ij}\) are
\(\sum_{a,b} z^r_{ia}\otimes z^r_{ab}\otimes z^r_{bj}\).
Contraction with \(\varepsilon\) on either side gives \(z^r_{ij}\).
Both antipode identities on generators are exactly the two matrix
relations. They propagate to products: for example
\[
 \sum_{(a),(b)} S(b_{(1)})S(a_{(1)})a_{(2)}b_{(2)}
  =\varepsilon(a)\sum_{(b)}S(b_{(1)})b_{(2)}
  =\varepsilon(a)\varepsilon(b)1 ;
\]
the other identity contracts \(b_{(1)}S(b_{(2)})\) first.
Thus \(H\) is Hopf. Sending \(Z_r\) entrywise to \(M_r\) defines a
unital action of \(H\) on \(V\), by the relations defining \(M_{r+1}\).

\smallskip\noindent\emph{Action on words.}
Let \(R=T_k(V)=\bigoplus_{d\ge0}V^{\otimes d}\) with concatenation
and \(V^{\otimes0}=k\). On \(V^{\otimes d}\), \(d\ge1\), act by the
\(d\)-fold coproduct followed by the action on each tensor factor;
on \(k\) act by \(\varepsilon\). These are representations because
\(\Delta,\varepsilon\) preserve products. Coassociativity lets us
split the iterated coproduct between the first \(d\) positions and
the last \(d'\), giving the module-algebra multiplication rule on
words of lengths \(d,d'>0\). For length zero it is the counit law.

Put \(h=z^0_{33}\), so \(\varepsilon(h)=1\). On tensors of positive
length \(d\) its action is the sum over the intermediate indices of
\[
 (M_0)_{3i_1}\otimes(M_0)_{i_1i_2}\otimes\cdots\otimes
                  (M_0)_{i_{d-1}3}.
\]
This reads \((M_0)_{33}\) for \(d=1\). Reading the factors
from right to left as edges from column to row, a nonzero summand
would give a path from \(3\) back to itself. Column \(3\) can lead
only into \(D\), and every column in \(D\) can lead only into \(D\).
Thus each term has a zero factor. Consequently \(h\cdot r\) is
the scalar component of \(r\), times \(1\), for every \(r\in R\).
In particular
\[
 (h\cdot x)y-y(h\cdot x)=0 .
\]
The two orders \(xy,yx\) are distinct; at \(x=y=1\) their groups take
values \(1,-1\). Hence the identity is essential in every characteristic.

Finally, \(V\) is infinite-dimensional: if \(\dim_K C=d<\infty\)
then \(d>0\), whereas left multiplication by \(X,Y\) gives inverse
\(K\)-linear maps \(C^2\rightleftarrows C^3\), forcing \(2d=3d\).
Choose independent \(u,v\in V\) and extend them to a \(k\)-basis.
Tensor words in \(u,v\) are independent. Given a nonzero associative
polynomial in variables \(x_1,\dots,x_m\), substitute \(x_i=uv^i\).
Every substituted word has a unique parsing at its occurrences of \(u\);
the lengths of the successive runs of \(v\)'s recover its indices.
Distinct monomials, including the empty one, therefore remain distinct.
The value is nonzero, proving that \(R\) is not PI.
\end{proof}

\end{document}